\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d7db27ba3b65be286fb6383a8bed979c58edaa7a5c71cf20cd8ba668a1926b4e}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\nset}[1]{[#1]}
\newcommand{\V}[1]{V_{#1}}
\newcommand{\st}{\ast}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceilp}[1]{\lceil #1\rceil_{+}}
\newcommand{\zf}[1]{#1^{0}}
\newcommand{\KA}[1]{K_{#1}}
\newcommand{\GA}[1]{G_{#1}}
\newcommand{\RM}[2]{R(#1,#2)}
\newcommand{\RMs}[2]{\mathcal R(#1,#2)}
\newcommand{\Hc}[3]{\mathrm H(#1,#2,#3)}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\lift}[1]{[#1]}
\newcommand{\resid}[2]{[#1]_{#2}}
\newcommand{\FR}[2]{\mathrm{Row}_{#1,#2}}
\newcommand{\FC}[2]{\mathrm{Col}_{#1,#2}}
\newcommand{\AF}[2]{A_{#1,#2}}
\newcommand{\Sub}[2]{\mathcal S_{#1,#2}}
\newcommand{\BI}[2]{B_{#1,#2}}

\newcommand{\onface}{\preceq}
\DeclareMathOperator{\mr}{mr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Sol}{Sol}

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\alt}{alt}
\DeclareMathOperator{\fsign}{fs}
\DeclareMathOperator{\hit}{hit}
\newcommand{\E}{\mathbb E}

\title{Solution density of binary semi-linear systems and linear hashing of low-degree zero sets}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Solution density of semi-linear systems}

\hypersetup{
  pdftitle={Solution density of binary semi-linear systems and linear hashing of low-degree zero sets},
  pdfauthor={Yifeng Li},
  pdfsubject={For a binary partial matrix A with n columns, a semi-linear system Mx = f(x) for A has M agreeing with A at the specified entries and f\_i depending only on the coordinates at the stars of row i; at prescribed min-rank r the supremal solution density is 1 for r = 0, 1/2 for r = 1 and 1/4 for every r >= 2, approached by explicit face matrices of unbounded min-rank; for right sides of Boolean degree at most d >= 1 every system with a solution has solution density at most 2\textasciicircum(-mr(A)\textasciicircum(1/d)/(51e)), and for d a power of two the exponent 1/d cannot be raised; for a nonempty common zero set C of polynomials of degree at most d over F\_2 with s = n - log\_2 |C| and 0 < epsilon, delta <= 1/2, a uniform random t-dimensional subspace U has (1-epsilon)2\textasciicircum(t-s) <= |C cap (x+U)| <= (1+epsilon)2\textasciicircum(t-s) for every coset x+U except with probability at most delta whenever s + 32(d log\_2(2+s/d) + log\_2(1/epsilon) + log\_2(1/delta)) <= t <= n},
  pdfkeywords={min-rank, semi-linear systems, partial matrices, Cayley graphs, Boolean degree, Reed-Muller codes, linear hashing, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle
\vspace{-0.3in}

\begin{abstract}
For a partial matrix $A$ over $\F$ with $n$ columns, a semi-linear system for $A$ is a pair $(M,f)$ of a
matrix $M$ agreeing with $A$ at the specified entries and functions $f_i$ depending only on the
coordinates at the stars of row $i$; its solution density is the fraction of the $x\in\F^n$ with
$Mx=f(x)$. At prescribed min-rank $r$, the supremal solution density is $1$ for $r=0$, $1/2$ for $r=1$
and $1/4$ for every $r\ge2$. We construct explicit face matrices of unbounded min-rank whose systems
approach the latter density. For right sides of Boolean degree at most $d\ge1$, every system with a
solution has solution density at most $2^{-\mr(A)^{1/d}/(51e)}$, and for every $d$ that is a power of two the exponent $1/d$
cannot be replaced by a larger one. The proof of this bound uses a linear covering theorem for common zero sets of
polynomials of degree at most $d$ over $\F$. For a nonempty such set $C\subseteq\F^n$ with
$s=n-\log_2\card C$ and $0<\epsilon,\delta\le1/2$, a uniform random $t$-dimensional subspace $U$ has
$(1-\epsilon)2^{t-s}\le\card{C\cap(x+U)}\le(1+\epsilon)2^{t-s}$ for every coset $x+U$, except with
probability at most $\delta$, whenever the integer $t$ satisfies
$s+32(d\log_2(2+s/d)+\log_2(1/\epsilon)+\log_2(1/\delta))\le t\le n$. In particular the required
excess dimension $t-s$ is independent of $n$ apart from $t\le n$. All results are formalised in
Lean~4.
\end{abstract}

\keywords{min-rank, semi-linear systems, partial matrices, Cayley graphs, Boolean degree, Reed--Muller
codes, linear hashing, formal verification}

\section{Introduction}\label{sec:intro}

Jukna and Schnitger~\cite{JuknaSchnitger} introduced the systems of \cref{def:systems} to reduce the
linearisation of depth-two circuits (their Conjecture~1, p.~2) to counting solutions: by their
Corollary~2.4 (p.~7), Conjecture~1 follows from their Conjecture~2 (p.~4), that there is an absolute
$\epsilon>0$ such that every solution for every partial matrix $A$ with $n$ columns has at most $2^{n-\epsilon\mr(A)}$ points.
Affine right sides allow at most $2^{n-\mr(A)}$ points (p.~4). Their solutions (Definition~1.2, p.~3)
are sets on which a system holds, identified with independent sets of $\GA A$ (Theorem~5.2 and
Remark~5.4, pp.~14--15); here $L=\card{\Sol(M,f)}$ counts the whole satisfying set, and
\cref{prop:dictionary}(f) identifies the greatest $L$ with $\alpha(\GA A)$. They observe
that every solution has at most $2^n/k$ points when $\GA A$ has a $k$-clique, and ask in
Problem~9.4 (p.~20) for a lower bound on the clique number of $\GA A$ in terms of $\mr(A)$.

We study two extremal functions suggested by Conjecture~2 and Problem~9.4, namely the least clique
number and the supremal solution density at each exact min-rank. The work of kolinhuang0427~\cite[\S3, Theorem~2,
lines 136--139]{KolinMinrank} gives $n\times n$ matrices $A$ for which $\GA A$ has clique number $4$ and $\mr(A)>n^{1/5}/40$ for
$n\ge40^5$, with a column min-rank argument (\S4, Lemma~3.2(1), lines 155--161), both proved in Lean~\cite[lines 2105 and
2258]{KolinMinrankLean}. ObuchiYuki~\cite[Result and Proof, lines 13--31]{Obuchi} reports a refutation
of Conjecture~2, with min-rank at least $n^{3/4}$ and a solution of at least $2^{n-n^{1/4}}$ points, from the
theorem of Lubetzky and Stav~\cite[Theorem~1.1, p.~4]{LubetzkyStav} that for $\epsilon>0$ and large
$n$ some $n$-vertex graph has binary min-rank at least $n^{1-\epsilon}$ and an index code of length
at most $n^\epsilon$.

\Cref{thm:density} determines both quantities at every exact rank, the least clique number and the
supremal density being $(1,1)$, $(2,1/2)$ and $(4,1/4)$ for $r=0$, $r=1$ and $r\ge2$, with the
supremum attained for $r\le2$; for every $r\ge2$ and $\epsilon>0$ one matrix of min-rank exactly $r$
realises both up to the density error $\epsilon$, having no five-clique in $\GA A$ and a system of
density at least $1/4-\epsilon$. So no density bound depending only on $\mr(A)$ tends to zero
(\cref{cor:extremal}). The witnesses come from the face matrices of \cref{prop:faces}; for $t\ge3$
and $\AF{t^3}t$ with $n$ columns and $D=\log_2n$ the min-rank lies between $D/(8\log_2D)$ and
$8D/\log_2D$, and if moreover $2(t+1)\le t^{3/2}$, broadcasts of $\ceilp{\log_2(6t^3)}$ bits exist
while every linear broadcast has at least $(t+4)/2$ bits (\cref{prop:faces}(ii)).

Between the affine bound and the failure of Conjecture~2 lies the degree of the right sides. If every
$f_i$ has Boolean degree at most $d\ge1$ and $L>0$, then $L\le2^{n-\mr(A)^{1/d}/(51e)}$
(\cref{thm:degree}(a)).
For $d=2^a$ the intersection matrices of \cref{def:intersection} carry systems of degree at most $d$
with identity completion and many solutions, and the exponent $1/d$ cannot be replaced by a larger
one (\cref{thm:degree}(b),(c)). At $d=1$, \cref{cor:affine} gives $L\,2^{\mr(A)}\le2^n$, with equality
for some system.

Both \cref{thm:degree} and \cref{thm:hashing} rest on \cref{lem:agreement}: given fixed tests $Q_k$
($k\in\nset q$) of degree at most $d$ and a linear map $B\colon\V t\to\V n$, at least a $2^{-dq\RM td}$ fraction of
base points $x$ induce exactly the same $q$ restricted functions $z\mapsto Q_k(x+Bz)$ as a specified
base point, where
$\RM td=\sum_{j\le d}\binom tj$. At a base point whose translate misses a common zero set $C$ of
degree at most $d$ this yields a cover of small dimension (\cref{prop:cover}), which for $C=\Sol(M,f)$
becomes a completion of small rank. At a base point whose translate meets $C$ in too few or too many
points, it shows that the deviation forces at least a $2^{-dq\RM td}$ fraction of base points, $q$ being the
number of tests after compression of the defining tests (\cref{lem:compress}), to exhibit a
corresponding deviation; the moment
bounds of \cref{lem:moment} make this unlikely for random tuples, and this controls all cosets of a
uniform random subspace.

For a nonempty common zero set $C\subseteq\V n$ of degree at most $d\ge1$ with $s=n-\log_2\card C$
and $0<\epsilon,\delta\le1/2$, \cref{thm:hashing} shows that all but a $\delta$-fraction of the
subspaces $U$ of dimension $t$ have $(1-\epsilon)2^{t-s}\le\card{C\cap(x+U)}\le(1+\epsilon)2^{t-s}$
for every $x$, whenever $s+32(d\log_2(2+s/d)+\log_2(1/\epsilon)+\log_2(1/\delta))\le t\le n$; apart
from $t\le n$ the condition involves $n$ only through $s$. For arbitrary sets the following is known. Dhar and
Dvir~\cite[Theorem~2.4, p.~5]{DharDvir} show that, for $\tau,\delta\in(0,1)$ and sets $S\subseteq\F^n$
above an explicit size, some $t\ge\log_2\card S-4\log_2\bigl(m\max(4(1+\tau)/(\tau\delta)^2,1)\bigr)-20$,
$m=\log_2(\card S(\card S-1)/\delta)$, has all but a $\delta$-fraction of the surjective linear maps
$\phi\colon\F^n\to\F^t$ with the push-forward of the uniform distribution on $S$ within $\tau2^{-t}$ of uniform
in $\ell_\infty$. Lund~\cite[Corollary~1.3, p.~4]{Lund} shows that a uniform linear map or
surjection $\mathbb F_q^n\to\mathbb F_q^b$ has all fibres on $S$ within a factor $1\pm\tau$ of their
mean with probability greater than $1-\delta$ when $b=h-\log_qh-\log_q(1/(\tau^2\delta))-O(1)$,
$h=\log_q\card S$, and \cite[Corollary~1.4, p.~4]{Lund} that, for fixed $q$, a mean fibre size
$\mu\ge C_qb/(\tau^2\delta)$ suffices. Kumar~\cite[Theorem~4, p.~5]{Kumar} shows that for
$\card S=m>N\ln N$, $N=2^\ell$, and every $\eta\in(0,1)$, a uniform linear map $\F^u\to\F^\ell$ has
all loads within $5\sqrt{m\ln N/(\eta N)}$ of $m/N$ with probability at least $1-\eta$. Doron,
Leonov, Mosheiff, Navas, Resch and Ribeiro~\cite[Theorem~2.4, p.~14]{DLMNRR} show, for a normalised
nonnegative function $f$ on $\mathbb F_q^n$ and $\beta=\frac1n\log_q\lVert f\rVert_\infty$, that the
image of a uniform $n\times k$ generator matrix of rate $k/n=\beta+\eta$ has relative deviation at
most $q^{-\eta n/12}$ simultaneously for all translates of $f$, once $\eta n\ge240\log_qn$, except
with probability at most $4q^{1-\eta n/3}+q^{k-n+1}/(q-1)^2+q^{2n-\eta^2n^2/1440}$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0162}{\texttt{B0162}} of the repository
\cite{clarelab2026math}, published by the author, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0051/lean}{\texttt{papers/P0051/lean}} of
\cite{li2026math}; \cref{app:lean} lists the declarations.

\section{Systems, independent sets and broadcasts}\label{sec:defs}

Throughout, $\N\ni0$, $\F=\Z/2$, $\nset n=\{0,\dots,n-1\}$ and $\V n=\F^{\nset n}$. We use
truncated natural subtraction in natural-number indices and natural-number division in combinatorial
indices. All other numerical inequalities involving logarithms, densities, and nonintegral powers are
over the reals. Denominators in real quotients are positive unless explicitly specified otherwise.
Indicators take values in the field or in the reals according to the ambient expression. Further
$\binom ab=0$ for $b>a$, and $\ceilp x$ is the least natural number $\ge x$.

\begin{definition}\label{def:systems}
Let $F,I,J$ be sets. A \emph{partial matrix} $A$ over $F$ on $I\times J$ has entries $A_{ij}\in F$
(\emph{specified}) or $A_{ij}=\st$ (\emph{stars}); $D_i=\{j:A_{ij}=\st\}$, and if $F$ has a zero,
$\zf A$ replaces every star by $0$. A \emph{completion} is an $M\in F^{I\times J}$ equal to $A$ at the
specified entries. Maps $f_i\colon F^J\to F$ ($i\in I$) are \emph{consistent} with $A$ if
$f_i(x)=f_i(y)$ whenever $x_j=y_j$ for all $j\in D_i$. For a field $F$ and finite $J$, $\mr(A)$ is the
infimum in $\N$ of the ranks of completions. For a finite commutative ring $F$ and finite $I,J$,
$\Sol(M,f)=\{x\in F^J:(Mx)_i=f_i(x)\text{ for all }i\}$. A \emph{system for} $A$ is a pair $(M,f)$
of a completion and a consistent family.
\end{definition}

\begin{definition}\label{def:graph}
Let $A$ be a partial matrix over $\F$ on $I\times J$, $J$ finite. Put
$\KA A=\{z\in\F^J:\exists i,\ z|_{D_i}=0,\ (\zf Az)_i=1\}$ and let $\GA A$ be the Cayley graph on
$\F^J$: distinct $x,y$ are adjacent if $y=x+g$ or $x=y+g$ for some $g\in\KA A$. A \emph{$k$-clique}
is a set of $k$ distinct pairwise adjacent vertices, \emph{independent} sets have no adjacent pair,
and $\GA A$ is \emph{$k$-colourable} if some $c\colon\F^J\to\nset k$ separates adjacent vertices. A
map $w$ from $\F^J$ to a set is a \emph{broadcast} for $A$ if $(\zf Ax)_i=(\zf Ay)_i$ whenever
$w(x)=w(y)$ and $x|_{D_i}=y|_{D_i}$.
\end{definition}

\begin{definition}\label{def:degree}
For finite $J$ and $d\in\N$, $g\colon\F^J\to\F$ has \emph{degree at most} $d$ if
$g(x)=\sum_{T\subseteq J}c_T\prod_{j\in T}x_j$ for all $x$, with $c_T\in\F$ and $c_T=0$ for
$\card T>d$. Put $\RM td=\sum_{j=0}^{\min(t,d)}\binom tj$. A set $C\subseteq\V n$ is a \emph{common
zero set of degree at most} $d$ if $C=\{x:P_i(x)=0\ \forall i\in\nset m\}$ for some $m\in\N$ and maps
$P_i\colon\V n\to\F$ of degree at most $d$.
\end{definition}

Jukna and Schnitger~\cite[Theorem~6.2 and Corollaries~6.3--6.4, pp.~15--16]{JuknaSchnitger} show,
for a partial matrix $A$ over $\F$ with $n$ columns, that a linear subspace is a solution for $A$ in
their sense exactly when it lies in the kernel of a
completion, that the largest linear solution has $2^{n-\mr(A)}$ elements, and that $\mr(A)$ is the
least rank of a matrix $H$ with $Hx\ne0$ for all $x\in\KA A$. Byrne and
Calderini~\cite[Definition~III.8 and Lemma~III.9, p.~7]{ByrneCalderini} define a min-rank for index
coding with coded side information and show that it is the length of an optimal linear index code.
For functional index coding, Gupta and Rajan~\cite[Propositions~1--2, p.~5]{GuptaRajan} show that an
encoding meets all demands exactly when it separates the pairs joined in a confusion graph, so that
such encodings come from vertex colourings of that graph.

\begin{proposition}\label{prop:dictionary}
Let $I,J$ be sets, $J$ finite. (a) Over a field, $\mr(A)\le\rank M$ for every completion $M$, with
equality for some $M$. Let $A$ be over $\F$. (b) $0\notin\KA A$; $x,y$ are adjacent iff
$x+y\in\KA A$; and if $z|_{D_i}=0$, then $(Mz)_i=(\zf Az)_i$ for every completion $M$. (c) If $I$ is
finite and $(M,f)$ is a system for $A$, then $x+y\notin\KA A$ for all $x,y\in\Sol(M,f)$. (d) If $I$ is
finite and $x+y\notin\KA A$ for all $x,y\in S\subseteq\F^J$, then $S\subseteq\Sol(\zf A,f)$ for some
consistent $f$. (e) If $Q,S\subseteq\F^J$, $x+y\in\KA A$ for distinct $x,y\in Q$ and $x+y\notin\KA A$
for all $x,y\in S$, then $\card Q\,\card S\le2^{\card J}$. Let now $I=\nset m$ and $J=\nset n$.
(f) The greatest $\card{\Sol(M,f)}$ over systems $(M,f)$ for $A$ is the independence number
$\alpha(\GA A)$, the greatest size of an independent set. (g) The greatest dimension of a subspace of
$\V n$ without adjacent members in $\GA A$ is $n-\mr(A)$. (h) The least $k$ such that some linear map
$\V n\to\V k$ is a broadcast for $A$ is $\mr(A)$. (i) For arbitrary sets $I$ and finite $J$, a map $w$
from $\F^J$ to a set is a broadcast for $A$ if and only if $w(x)\ne w(y)$ for all adjacent $x,y$ in
$\GA A$.
\end{proposition}

\begin{proof}
(a) $\zf A$ is a completion, so the infimum is attained. (b) Since $\zf A0=0$, the zero vector is not
in $\KA A$. The difference between two completions in row $i$ is supported on $D_i$, proving the last
assertion. Further, $y=x+g$ and $x=y+g$ both mean $g=x+y$. (c) A row $i$ witnessing $x+y\in\KA A$
gives $f_i(x)=f_i(y)$, whereas $(M(x+y))_i=(\zf A(x+y))_i=1$ by (b). (d) Let $f_i(x)=(\zf Ay)_i$ for a
chosen $y\in S$ agreeing with $x$ on $D_i$, and $f_i(x)=0$ if there is none; two choices $y,y'$ give
the same value, since otherwise $i$ witnesses $y+y'\in\KA A$. (e) $(q,y)\mapsto q+y$ is injective on
$Q\times S$, as $q+q'=y+y'$ with $q\ne q'$ would give $y+y'\in\KA A$.

(f) By (b) and (c), every $\Sol(M,f)$ is independent. Conversely, an independent set $S$ has
$x+y\notin\KA A$ for all $x,y\in S$, by (b) when $x\ne y$ and as $x+x=0$ otherwise, so by (d) it lies in
some $\Sol(\zf A,f)$, and $(\zf A,f)$ is a system.

(g) For a completion $M$ and $x,y\in\ker M$, a row $i$ witnessing $x+y\in\KA A$ would give
$(\zf A(x+y))_i=(M(x+y))_i=0$ by (b); so $\ker M$ has no adjacent members, and for $\rank M=\mr(A)$ its
dimension is $n-\mr(A)$. Conversely let $W$ be a subspace without adjacent members. On $W$, the
restriction of $x\mapsto(\zf Ax)_i$ vanishes on the kernel of $x\mapsto x|_{D_i}$, as $x$ and $0$ are not
adjacent. It therefore factors through this projection and extends to a linear functional on
$\F^{D_i}$. Correcting each row by that functional produces a completion annihilating $W$, so
$\dim W\le n-\mr(A)$.

(h) Let $w\colon\V n\to\V k$ be a linear broadcast. If $x,y\in\ker w$ and $i$ witnesses
$x+y\in\KA A$, then $x$ and $y$ agree on $D_i$ and the broadcast condition gives
$(\zf A(x+y))_i=0$, which is impossible; so $n-k\le\dim\ker w\le n-\mr(A)$ by (g). Conversely, a
completion $M$ of rank $\mr(A)$ followed by an isomorphism of its image onto $\V{\mr(A)}$ is a
broadcast: if $Mx=My$ and $x,y$ agree on $D_i$, then $(\zf A(x+y))_i=(M(x+y))_i=0$ by (b).

(i) If $x,y$ are adjacent, a row $i$ witnessing $x+y\in\KA A$ has $x|_{D_i}=y|_{D_i}$ and
$(\zf Ax)_i\ne(\zf Ay)_i$, so a broadcast separates $x$ and $y$. Conversely, if $w(x)=w(y)$,
$x|_{D_i}=y|_{D_i}$ and $(\zf Ax)_i\ne(\zf Ay)_i$, then $i$ witnesses $x+y\in\KA A$, so $x,y$ are adjacent
by (b).
\end{proof}

\section{Solution density at prescribed min-rank}\label{sec:faces}

\begin{theorem}\label{thm:density}
For $r\in\N$ let $\Omega_r$ be the set of clique numbers of $\GA A$ and $\Delta_r$ the set of the
ratios $\card{\Sol(M,f)}/2^n$ for systems $(M,f)$ for $A$, over all $m,n\in\N$ and all partial
matrices $A$ over $\F$ on $\nset m\times\nset n$ with $\mr(A)=r$. The least element of $\Omega_r$
and the least upper bound of $\Delta_r$ are
\[
(1,1)\ (r=0),\qquad(2,1/2)\ (r=1),\qquad(4,1/4)\ (r\ge2),
\]
and for $r\le2$ the least upper bound lies in $\Delta_r$. More precisely, write $L=\card{\Sol(M,f)}$
for a system $(M,f)$.
\begin{enumerate}[label=(\roman*)]
\item For all $m,n\in\N$ and every partial matrix $A$ over $\F$ on $\nset m\times\nset n$:
$\mr(A)=0$ if and only if $\KA A=\emptyset$; if $\mr(A)=0$, some system for $A$ has $L=2^n$; if
$\mr(A)\ge1$, then $\GA A$ contains a $2$-clique and $2L\le2^n$ for every system for $A$; if
$\mr(A)\ge2$, then $\GA A$ contains a $4$-clique and $4L\le2^n$ for every system for $A$.
\item For all $r\in\N$ and $\epsilon\in\R$ with $r\ge2$ and $\epsilon>0$ there are $m,n\in\N$ and a
partial matrix $A$ over $\F$ on $\nset m\times\nset n$ with $\mr(A)=r$, no $5$-clique in $\GA A$ and a
system for $A$ with $(1/4-\epsilon)2^n\le L$.
\item There are $n\in\N$ and a partial matrix $A$ over $\F$ on $\nset1\times\nset n$ with $\mr(A)=1$,
no $3$-clique in $\GA A$ and a system for $A$ with $2L=2^n$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (i) and (iii)]
Call a column $j$ active if some $A_{ij}=1$; then $e_j\in\KA A$. If $\KA A=\emptyset$, no column is
active and the zero matrix completes $A$. If $\mr(A)=0$, a completion of rank $0$ is zero, so
$(\zf Az)_i=0$ whenever $z|_{D_i}=0$ by \cref{prop:dictionary}(b); hence $\KA A=\emptyset$, and $M=0$,
$f=0$ give $L=2^n$. If $\mr(A)\ge1$, some $j$ is active and $\{0,e_j\}$ is a $2$-clique. If no row has
a $0$ in an active column and a $1$ elsewhere, then $M_{ij}=c_iu_j$, with $c_i=1$ if row $i$ contains
a $1$ and $c_i=0$ otherwise, and $u_j=1$ if $j$ is active and $u_j=0$ otherwise, is a completion of
rank at most $1$. So $\mr(A)\ge2$ gives $A_{ia}=0$, $A_{ib}=1$ with $a$ active, and
$\{0,e_a,e_b,e_a+e_b\}$ is a $4$-clique, since its pairwise sums lie in
$\{e_a,e_b,e_a+e_b\}\subseteq\KA A$, row $i$ witnessing $e_a+e_b$. The bounds on $L$ follow from
\cref{prop:dictionary}(b),(c),(e). For (iii) take $A=M=(1)$ and $f=0$: $1\le\mr(A)\le\rank M=1$ by
(i), $\Sol(M,f)=\{0\}$, and $\GA A$ has two vertices.
\end{proof}

Part (ii) and the values of the extremal quantities are proved in \cref{sec:faces-prefix}.

\subsection{Face matrices}\label{sec:faces-faces}

\begin{definition}\label{def:faces}
A \emph{sign vector} of length $N$ is an $x\in\{-1,0,1\}^{\nset N}$; $\wt(x)$ is the number of $k$
with $x_k\ne0$, and likewise for binary vectors, and $x\onface v$ means $v_k=x_k$ whenever $x_k\ne0$.
Put $\tw(x)_k=(-1)^{k+1}x_k$. Then $\alt(x)$ is the number of maximal runs of equal letters in
$\tw(x)_0\cdots\tw(x)_{N-1}$ after the zeros are deleted, and $\fsign(z)$ is the first nonzero letter
of $z$, or $0$. For $t\in\N$, $\FR Nt=\{x:N-t\le\alt(x)\}$, and $\FC Nt$ is the set of its members
without zeros. For $\iota\colon I\to\{-1,0,1\}^{\nset N}$ and $\kappa\colon J\to\{-1,0,1\}^{\nset N}$
the \emph{face pattern} $A(\iota,\kappa)$ on $I\times J$ has entry $1$ if $\iota(i)\onface\kappa(j)$,
otherwise $0$ if $-\iota(i)\onface\kappa(j)$, otherwise $\st$. The \emph{face matrix} $\AF Nt$ is the
face pattern of the inclusions of $\FR Nt$ and $\FC Nt$.
\end{definition}

For example, let $N=3$, $t=1$ and $x=(1,0,-1)$. Then $\tw(x)=(-1,0,1)$, $\alt(x)=2$ and
$\fsign(\tw x)=-1$. The $v\in\FC31$ with $x\onface v$ are exactly $(1,1,-1)$ and
$(1,-1,-1)$; their twists are $(-1,1,1)$ and $(-1,-1,1)$, and both have alternation $2$ and
$\fsign(\tw v)=-1$.

The twist turns each sign change of a zero-free $v$ between adjacent positions into a repetition of
$\tw(v)$, so $\alt(v)$ is $N$ minus the number of sign changes of $v$. Hence the columns of $\AF Nt$
are the zero-free vectors with at most $t$ sign changes, and for $t+1\le N$ there are
$2\sum_{j\le t}\binom{N-1}j$ of them, by the bijection in the proof of \cref{prop:faces}(i), although
every sign vector with $N-t\le\alt(x)$ is a row.

For a completion $M$ of $A(\iota,\kappa)$ let $E(x)$ be the span of the columns $M_{\cdot j}$ with
$x\onface\kappa(j)$. Alishahi and Hajiabolhassan~\cite[\S2 and proof of Lemma~1,
pp.~4--7]{AlishahiHajiabolhassan} label a signed vector by its alternation number and its first
nonzero sign, and use that two comparable signed vectors with the same alternation number have the
same first nonzero sign. Alishahi and Meunier~\cite[proof of Theorem~1, \S3, p.~5]{AlishahiMeunier}
sign a sum of ranks by ordering two spans; below, the two spans belong to opposite faces. The idea of
\cref{lem:opposite-spans} is as follows. A row $x$ has a column on its face, which is $1$ in row $x$,
whereas every column on the opposite face is $0$ there; so $E(x)\ne E(-x)$, and with $r=\rank M$ both
dimensions lie between $1$ and $r-1$. Spans shrink as faces grow: $x\onface y$ gives
$E(y)\subseteq E(x)$. A row $x$ is labelled by $\dim E(x)+\dim E(-x)$, shifted to start at $N-t$,
with a sign recording which of $E(x)$, $E(-x)$ comes first in a fixed order; every other nonzero
sign vector is labelled by a given odd map $\lambda$ with $0<\card{\lambda}<N-t$ there, and $0$ by $0$. This labelling is odd and never gives opposite labels to two distinct nested nonzero vectors, so the
octahedral Tucker lemma bounds $N$ by the largest label, $N-t+2r-4$.

\begin{lemma}\label{lem:opposite-spans}
Let $I,J$ be finite sets with $I\ne\emptyset$, $\iota,\kappa$ as in \cref{def:faces}, $t+1\le N$, and
$\lambda\colon\{-1,0,1\}^{\nset N}\to\Z$. Assume that for every $i$, $\iota(i)\ne0$,
$\iota(i')=-\iota(i)$ for some $i'$, and $\iota(i)\onface\kappa(j)$ for some $j$; that
$\lambda(x)\ne0$, $\card{\lambda(x)}+t<N$ and $\lambda(-x)=-\lambda(x)$ for every $x\ne0$ outside
$\iota(I)$; and that $\lambda(x)\ne-\lambda(y)$ whenever $x,y\notin\iota(I)$, $x\ne0$, $x\ne y$ and
$x\onface y$. Then $t+4\le2\rank M$ for every completion $M$ of $A(\iota,\kappa)$; in particular
$t+4\le2\mr(A(\iota,\kappa))$.
\end{lemma}

\begin{proof}
Let $r=\rank M$, $d(x)=\dim E(x)$, $x=\iota(i)$ and $x\onface\kappa(j)$. Then $M_{ij}=1$, while
$M_{ij'}=0$ whenever $-x\onface\kappa(j')$, as $x\ne0$. So $M_{\cdot j}\in E(x)\setminus E(-x)$,
$d(x)\ge1$, and $d(-x)<r$; with a row equal to $-x$, $1\le d(\pm x)\le r-1$. Fix an injective code of
the subspaces of $\F^I$ in $\N$. On $\iota(I)$ let $\lambda'(x)=\pm(N-t+d(x)+d(-x)-2)$, with sign $+$
exactly when $E(x)$ has the smaller code. Set $\lambda'(0)=0$ and $\lambda'(x)=\lambda(x)$ for nonzero
$x\notin\iota(I)$. We use the octahedral Tucker lemma in the following form: if
$\lambda'\colon\{-1,0,1\}^{\nset N}\to\Z$ satisfies $0<\card{\lambda'(x)}\le m$ and
$\lambda'(-x)=-\lambda'(x)$ for $x\ne0$, and $\lambda'(x)\ne-\lambda'(y)$ whenever $0\ne x\onface y$ and
$x\ne y$, then $N\le m$. Take $m=N-t+2r-4$. As $\iota(I)=-\iota(I)$ and $E(x)\ne E(-x)$, $\lambda'$ is
odd; $N-t\le\card{\lambda'}\le m$ on $\iota(I)$, and $\card{\lambda'}<N-t$ elsewhere. Let
$0\ne x\onface y$, $x\ne y$, and $\lambda'(x)=-\lambda'(y)$. The magnitudes exclude that exactly one of
$x,y$ lies in $\iota(I)$, and the hypothesis on $\lambda$ that neither does. If both do, then
$E(\pm y)\subseteq E(\pm x)$, equal magnitudes force equality in both inclusions, so
$\lambda'(x)=\lambda'(y)$ and hence $\lambda'(y)=0$, which is impossible. Hence $N\le m$, that is,
$t+4\le2r$.
\end{proof}

\begin{lemma}\label{lem:lifting}
Let $I$ be a set, $J$ a finite set, $\iota,\kappa$ as in \cref{def:faces}, $t+1\le N$, $\iota(i)\ne0$
and $N-t\le\wt(\iota(i))$ for all $i$, $A=A(\iota,\kappa)$, $\rho=\fl{(N-t-1)/2}$ and
$\beta=\sum_{k=0}^{\rho}\binom Nk$.
\begin{enumerate}[label=(\alph*)]
\item Let $I$ be finite, let some $\kappa(j_0)$ be the all-minus vector, and let every vector obtained
from it by changing one coordinate to $1$ be a value of $\kappa$. Then some $S\subseteq\F^J$ with
$x+y\notin\KA A$ for all $x,y\in S$ has $\card S=\beta2^{\card J}/2^{N+1}\ge
(\frac14-\frac{t+1}{4\sqrt N})2^{\card J}$, and some system $(M,f)$ for $A$ has
$(\frac14-\frac{t+1}{4\sqrt N})2^{\card J}\le\beta2^{\card J}/2^{N+1}\le\card{\Sol(M,f)}$.
\item Let $\rho',K\in\N$ with $2\rho'+t<N$, and let $c\colon\nset K\to\V N$ be such that for every
$w\in\V N$ there exists $m\in\nset K$ with $\wt(w+c_m)\le\rho'$. Then $\GA A$ is $2K$-colourable.
\item For every $N\ge1$ and $B\subseteq\V N$ with $2^N\le4\card B$, some $c\colon\nset{3N}\to\V N$
satisfies: for every $w\in\V N$ there is $m$ with $w+c_m\in B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $P$ be the $\nset N\times J$ matrix over $\F$ with $P_{kj}=1$ if $\kappa(j)_k=1$ and $P_{kj}=0$
otherwise, and let $p(z)=\sum_jz_j$. First, if $z\in\KA A$ and $p(z)=0$, then $\wt(Pz)\ge N-t$.
Indeed, let $i$ witness $z\in\KA A$ and $x=\iota(i)$, and let $S_\pm=\{j:\pm x\onface\kappa(j)\}$;
these sets are disjoint as $x\ne0$, and the stars of row $i$ are the other columns. So $z_j=0$ off
$S_+\cup S_-$, the row equation gives $\sum_{S_+}z_j=1$, and $p(z)=0$ gives $\sum_{S_-}z_j=1$. If
$x_k=1$, then $\kappa(j)_k=1$ for $j\in S_+$ and $\kappa(j)_k=-1$ for $j\in S_-$, so
$(Pz)_k=\sum_{S_+}z_j=1$; likewise $(Pz)_k=\sum_{S_-}z_j=1$ if $x_k=-1$. As $\wt(x)\ge N-t$, the claim
follows. Consequently $z+z'\notin\KA A$ whenever $p(z)=p(z')$, $\wt(Pz+c),\wt(Pz'+c)\le\rho'$ for
some $c\in\V N$ and $2\rho'+t<N$, since $p(z+z')=0$ and $P(z+z')=(Pz+c)+(Pz'+c)$ has weight at most
$2\rho'<N-t$.

(a) The linear map $z\mapsto(p(z),Pz)$ from $\F^J$ to $\F\times\V N$ is onto, as $e_{j_0}$ maps to
$(1,0)$ and $e_{j_0}+e_j$, for $\kappa(j)$ the all-minus vector with coordinate $k$ changed, maps to
$(0,e_k)$; so its fibres have $2^{\card J}/2^{N+1}$ elements. Let $S$ be the preimage of
$\{0\}\times\{w:\wt(w)\le\rho\}$. The ball has $\beta$ elements, which gives $\card S$, and $S$ has
the required property by the consequence above with $c=0$ and $\rho'=\rho$, as $2\rho+t<N$; by
\cref{prop:dictionary}(d), $S$ lies in some $\Sol(\zf A,f)$. For the estimate of $\beta$, split
$2^N=\sum_{k\le N}\binom Nk$ into the $\rho+1$ lowest terms, the $\rho+1$ highest terms, which also sum
to $\beta$ by symmetry, and the $N-2\rho-1\le t+1$ middle terms, each at most $\binom N{\fl{N/2}}$. As
$\binom N{\fl{N/2}}^2N\le4^N$, by induction on the central binomial coefficients, this gives
$2^N\le2\beta+(t+1)2^N/\sqrt N$, that is, $\beta\ge(\frac12-\frac{t+1}{2\sqrt N})2^N$.

(b) Colour $z$ by $p(z)$ and an index $m$ with $\wt(Pz+c_m)\le\rho'$. Two vertices of the same colour
are not adjacent by the consequence above and \cref{prop:dictionary}(b), so $2K$ colours suffice.

(c) For every $U\subseteq\V N$, $\sum_{c\in\V N}\card{\{w\in U:w+c\in B\}}=\card U\,\card B$, so, as
$2^N\le4\card B$, some translate of $B$ meets at least a quarter of $U$. Apply this assertion successively to the uncovered
set, whose size after $j$ steps is at most $2^N(3/4)^j$; as $(3/4)^{3N}2^N<1$, the set is empty after
$3N$ steps.
\end{proof}

\begin{proposition}\label{prop:faces}
\begin{enumerate}[label=(\roman*)]
\item Let $N,t\in\N$, $2\le t$, $t+1\le N$, $A=\AF Nt$, $n=\card{\FC Nt}$ and
$\rho=\fl{(N-t-1)/2}$. Then $n=2\sum_{j=0}^{t}\binom{N-1}j$, $t+4\le2\mr(A)$ and $\mr(A)\le t+2$; some
system $(M,f)$ for $A$ satisfies
\[
\Bigl(\frac14-\frac{t+1}{4\sqrt N}\Bigr)2^n\le\Bigl(\sum_{j=0}^{\rho}\binom Nj\Bigr)\frac{2^n}{2^{N+1}}
\le\card{\Sol(M,f)};
\]
if $2(t+1)\le\sqrt N$, then $\GA A$ is $6N$-colourable; and $\mr(A)\le k$ for every $k\in\N$ and every
linear broadcast $w\colon\F^{\FC Nt}\to\V k$ for $A$.
\item For $t\in\N$ let $A_t=\AF{t^3}t$, $n_t=\card{\FC{t^3}t}$, and let $\delta_t$ be the supremum of
$\card{\Sol(M,f)}/2^{n_t}$ over systems $(M,f)$ for $A_t$. Then $\delta_t\to\frac14$ as $t\to\infty$.
If $t\ge3$ and $D=\log_2n_t$, then $D/(8\log_2D)\le\mr(A_t)\le8D/\log_2D$, some system $(M,f)$ for
$A_t$ has $\bigl(\frac14-\frac{t+1}{4t^{3/2}}\bigr)2^{n_t}\le\card{\Sol(M,f)}$, and
$\frac14-\frac{t+1}{4t^{3/2}}\le\delta_t\le\frac14$; if moreover $2(t+1)\le t^{3/2}$, there are
broadcasts for $A_t$ into $\nset{6t^3}$ and into $\V b$, $b=\ceilp{\log_2(6t^3)}$, whereas every
linear broadcast for $A_t$ into $\V k$ has $t+4\le2k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $v$ without zeros let $D(v)=\{k<N-1:v_k\ne v_{k+1}\}$. The twist negates one entry of each
adjacent pair, so $\alt(v)=N-\card{D(v)}$, and $v\mapsto(v_0,D(v))$ is injective from $2^N$ vectors into
a set of $2\cdot2^{N-1}$, hence bijective; $\FC Nt$ corresponds to $\card D\le t$.

For the lower bound let $\iota$ take exactly the values in $\FR Nt$ and $\kappa$ every value in
$\FC Nt$, and apply \cref{lem:opposite-spans} with $\lambda(x)=\fsign(\tw x)\alt(x)$. If $x\onface y$,
the zero-free twisted word of $x$ is a subword of that of $y$, so $\alt(x)\le\alt(y)$; hence filling the
zeros of a row with $1$ gives a column extending it. Rows are nonzero as $\alt\le\wt$, negation
preserves $\alt$ and negates $\fsign\circ\tw$, and the constant vector $1$ is a row. A nonzero
$x\notin\FR Nt$ has $0<\alt(x)<N-t$, and for such $x\onface y$ equal magnitudes $\alt(x)=\alt(y)$ force
$\fsign(\tw x)=\fsign(\tw y)$, by the subword property, so $\lambda(x)=-\lambda(y)$ gives
$\lambda(y)=0$.

For the upper bound, a row $x$ has $\wt(x)\ge N-t$, so $x_k\ne0$ for some $k\le t$, and $M_{xv}=1$ if
$v_k=x_k$, else $0$, is a completion whose row $x$ is $(\ind{v_k=1})_v$ or its sum with the all-ones
row; so $\rank M\le t+2$.

The all-minus vector has $\alt=N$, and a change of one coordinate changes at most two adjacent pairs,
so $\alt\ge N-2\ge N-t$; \cref{lem:lifting}(a) gives the system. If $2(t+1)\le\sqrt N$, then
$(t+1)/(2\sqrt N)\le\frac14$, so $2^N\le4\sum_{j\le\rho}\binom Nj$ by the estimate of $\beta$ in the
proof of \cref{lem:lifting}, and \cref{lem:lifting}(c),(b) give $2\cdot3N$ colours. The bound on
linear broadcasts is \cref{prop:dictionary}(h), after relabelling rows and columns by ordinals.

(ii) Let $t\ge3$, so $N=t^3\ge9t$. By (i), $\binom ab\le a^b$ and $2(t+1)\le t^3\le t^t$,
$4\le n_t\le t^{4t}$; each factor of $\binom{t^3-1}t=\prod_{i<t}\frac{t^3-1-i}{t-i}$ is at least $t$, so
$n_t\ge t^t$. Hence $D\ge2$ and $t\log_2t\le D\le4t\log_2t\le t^4$. In both cases $t\le D$ and $D<t$
we get $D\le4t\log_2D$, so $D/\log_2D\le4t\le8\mr(A_t)$ by (i). Further $\log_2D\le4\log_2t$, so
$8D/\log_2D\ge2t\ge t+2\ge\mr(A_t)$. The system is that of (i), as $\sqrt{t^3}=t^{3/2}$; it gives the
lower bound on $\delta_t$, and \cref{thm:density}(i), after relabelling rows and columns by ordinals,
gives $\delta_t\le\frac14$ since $\mr(A_t)\ge2$. As $(t+1)/(4t^{3/2})\le1/(2\sqrt t)$, $\delta_t\to\frac14$.
If $2(t+1)\le t^{3/2}$, a $6t^3$-colouring of $\GA{A_t}$ from (i) is a broadcast by
\cref{prop:dictionary}(i), and so is its composite with an injection $\nset{6t^3}\to\V b$; a linear
broadcast into $\V k$ has $t+4\le2\mr(A_t)\le2k$ by (i).
\end{proof}

\begin{corollary}\label{cor:face-colouring}
\textup{(a)} For $N,\rho\in\N$ with $2\rho+1\le N$,
\[
 \frac14-\sqrt{\frac2\pi}\,\frac{N-2\rho-1}{4\sqrt N}\le\frac1{2^{N+1}}\sum_{j=0}^{\rho}\binom Nj .
\]
\textup{(b)} For $N,t\in\N$ with $2\le t$, $t+1\le N$ and $2(t+1)\le\sqrt N$, $\GA{\AF Nt}$ is
$4N$-colourable.
\end{corollary}

\begin{proof}
(a) As in the proof of \cref{lem:lifting}(a), $2^N\le2\sum_{j\le\rho}\binom Nj+(N-2\rho-1)\binom N{\fl{N/2}}$.
Wallis's inequality gives $\pi k\binom{2k}k^2\le16^k$, and with
$\binom{2k+1}k=\binom{2k+2}{k+1}/2$ this yields $\binom N{\fl{N/2}}\sqrt N\le\sqrt{2/\pi}\,2^N$ for
every $N$; dividing by $2^{N+1}$ gives (a).

(b) Let $\rho=\fl{(N-t-1)/2}$ and let $B$ be the set of $w\in\V N$ with $\wt(w)\le\rho$. Then
$N-2\rho-1\le t+1\le\sqrt N/2$ and $\sqrt{2/\pi}\le4/5$, so (a) gives $\card B\ge\frac3{10}2^N$, and
$2^N(2^N-\card B)^{2N}<2^{2N^2}$ as $2\cdot(7/10)^2<1$. For every $K$, averaging over $c\in\V N$ as in
the proof of \cref{lem:lifting}(c) gives $c\colon\nset K\to\V N$ such that at most
$(2^N-\card B)^K2^N/2^{NK}$ points $w$ have no $m$ with $w+c_m\in B$; for $K=2N$ this is less than $1$,
and \cref{lem:lifting}(b) with $\rho'=\rho$ gives $2K=4N$ colours.
\end{proof}

The full cube behaves in the same way. For $t+1\le N$ let $Q$ be the set of sign vectors of length
$N$ without zeros, and let $A$ be the face pattern of the inclusions of $\{x:N-t\le\wt(x)\}$ and $Q$.
Then $\card Q=2^N$, $t+4\le2\mr(A)$, $\mr(A)\le t+2$, and some system $(M,f)$ for $A$ has
$\bigl(\frac14-\frac{t+1}{4\sqrt N}\bigr)2^{2^N}\le\card{\Sol(M,f)}$. For the proof, apply
\cref{lem:opposite-spans} with $\lambda(x)=\fsign(x)\wt(x)$, a strict extension having larger weight,
and argue as in the proof of \cref{prop:faces}(i), with \cref{lem:lifting}(a).

\subsection{Prescribed min-rank}\label{sec:faces-prefix}

\begin{proof}[Proof of \cref{thm:density}(ii)]
Let $t=2r$, $\eta=\min(\epsilon,1/21)$ and $N=\ceilp{((t+2)/(4\eta))^2}+t+1$, so that
$(t+1)/(4\sqrt N)\le\eta$. Enumerate $\FR Nt$ as $g_0,\dots,g_{K-1}$ and $\FC Nt$ as
$\kappa_0,\dots,\kappa_{n-1}$, let $A_k$ be the face pattern of $(g_a)_{a<k}$ and $(\kappa_b)_{b<n}$, and
$a_k=\mr(A_k)$. Then $a_0=0$; appending row $k$ of $\zf{(A_{k+1})}$ to a completion of rank $a_k$ gives
$a_{k+1}\le a_k+1$; and $2a_K\ge t+4$ by the proof of \cref{prop:faces}(i). So $a_k=r$ for some $k$;
let $A=A_k$. Its rows have $\wt\ge N-t$ and its columns include the all-minus vector and its changes,
as $t\ge2$, so \cref{lem:lifting}(a) gives $S$ with $\card S\ge(\frac14-\eta)2^n>2^n/5$. A $5$-clique
would contradict \cref{prop:dictionary}(e), and \cref{prop:dictionary}(d) gives the system.
\end{proof}

\begin{proof}[Proof of the values in \cref{thm:density}]
For $r\ge1$ the lower bounds on clique numbers and the upper bounds on densities are
\cref{thm:density}(i), and \cref{thm:density}(ii),(iii) give no $5$-clique, resp.\ $3$-clique, and
densities above every $b<\frac14$, resp.\ equal to $\frac12$; for $r=2$ take the $2\times2$ identity,
$M=I$, $f=0$, $L=1$. For $r=0$, $\GA A$ has a vertex and $L\le2^n$, and $m=n=0$ gives $\KA A=\emptyset$,
so $\mr(A)=0$ by (i), one vertex and $L=1$.
\end{proof}

\begin{corollary}\label{cor:extremal}
(a) If $g\colon\N\to\R$ and $\card{\Sol(M,f)}\le g(\mr(A))2^n$ for all $m,n\in\N$, all partial
matrices $A$ over $\F$ on $\nset m\times\nset n$ and all systems $(M,f)$ for $A$, then $g(r)\ge\frac14$
for every $r\ge2$ and $g(r)\not\to0$ as $r\to\infty$. (b) For every real $c>0$ there are $m,n\in\N$, a
partial matrix $A$ over $\F$ on $\nset m\times\nset n$ and a system $(M,f)$ for $A$ with
$2^{n-c\mr(A)}<\card{\Sol(M,f)}$.
\end{corollary}

\begin{proof}
(a) follows from the value $\frac14$ in \cref{thm:density}, and (b) from (a) with $g(r)=2^{-cr}$ at
$r=\ceilp{2/c}+2$.
\end{proof}

\section{Linear covers of low-degree zero sets}\label{sec:cover}

A subspace $U\le\V n$ covers $C\subseteq\V n$ if $C+U=\V n$, that is, if every $x\in\V n$ has some
$c\in C$ with $x-c\in U$. For $d,t\in\N$ and $s\in\R$, $\Hc tds$ means
$(\ln2)\,d\,\RM td^2<2^{t-s}$.

\begin{proposition}\label{prop:cover}
Let $n,d\in\N$ with $1\le d$, and let $C\subseteq\V n$ be a nonempty common zero set of degree at most
$d$. Put $s=n-\log_2\card C\in\R$.
\begin{enumerate}[label=(\roman*)]
\item For every $t\in\N$ with $\Hc tds$ some subspace $U\le\V n$ with $\dim U\le t$ has, for every
$x\in\V n$, some $c\in C$ with $x-c\in U$.
\item Every subspace $U\le\V n$ with this property satisfies $s\le\dim U$.
\item $\Hc Tds$ holds for $T=\ceilp{s+32d\log_2(2+s/d)}$.
\end{enumerate}
\end{proposition}

The proof of (i) compares two bounds on the uncovered set $V_n\setminus(C+U)$. Starting from
$U=0$, a well chosen direction added to $U$ reduces the uncovered fraction to at most its square, so
that after $t$ steps at most the fraction $(1-p)^{2^t}$ of $\V n$ is uncovered, where
$p=\card C/2^n$. On the other hand, if $C$ is a common zero set of degree at most $d$, $\dim U=k$ and
some $x_0$ is uncovered, then the restrictions of the defining polynomials to $x_0+U$ span a space of
dimension at most $\RM kd$, and every $x$ at which the polynomials giving a basis of these
restrictions take on $x+U$ the same values as on $x_0+U$ is uncovered as well; by \cref{lem:agreement} such $x$ form at least the fraction
$2^{-d\RM kd^2}$ of $\V n$. Thus a nonempty uncovered set is not too small, and $\Hc tds$ makes the two
bounds incompatible. \Cref{lem:poly,lem:agreement} provide the second bound.

For a set $J$ and $d\in\N$ let $\RMs Jd$ be the $\F$-linear span, in the space of maps $\F^J\to\F$,
of the monomials $X_T(x)=\prod_{j\in T}x_j$ with $T\subseteq J$ finite and $\card T\le d$; write
$\ind U\in\F^J$ for the indicator vector of $U\subseteq J$.

\begin{lemma}\label{lem:poly}
\begin{enumerate}[label=(\roman*)]
\item Let $J,K$ be sets and $d,e\in\N$.
(a) If $J$ is finite, $g\colon\F^J\to\F$ has degree at most $d$ if and only if $g\in\RMs Jd$.
(b) If $J$ is finite, $\dim\RMs Jd\le\RM{\card J}d$.
(c) If $d\le e$, then $\RMs Jd\subseteq\RMs Je$.
(d) If $g\in\RMs Jd$ and $h\in\RMs Je$, then $gh\in\RMs J{d+e}$.
(e) If $\varphi\colon\F^K\to\F^J$ has $y\mapsto\varphi(y)_j$ in $\RMs K1$ for every $j\in J$, and
$g\in\RMs Jd$, then $g\circ\varphi\in\RMs Kd$.
(f) If $J$ is finite, $g\in\RMs Jd$ and $g(\ind U)=0$ for every $U\subseteq J$ with $\card U\le d$,
then $g=0$.
\item Let $n,b\in\N$ and $0\ne g\in\RMs{\nset n}b$. Then $2^n\le2^b\card{\{x\in\V n:g(x)=1\}}$.
\end{enumerate}
\end{lemma}

These are standard facts on Reed--Muller codes. Abbe, Shpilka and Ye~\cite[\S\S II-A--II-B,
pp.~4--5]{AbbeShpilkaYe} show that the evaluations of the multilinear monomials of degree at most $r$
in $m$ variables form a generator matrix of the Reed--Muller code of length $2^m$, and that its minimum
distance is $2^{m-r}$, by the decomposition $f=g+x_mh$ and induction on $m$.

\begin{proof}
(i) (a) A map of degree at most $d$ is a combination of monomials $X_T$ with $\card T\le d$; conversely
such combinations form a subspace containing these monomials. (b) $\RMs Jd$ is spanned by the
$\RM{\card J}d$ monomials $X_T$ with $\card T\le d$, counted by the size of $T$. (c) The spanning set
grows with $d$. (d) $X_TX_{T'}=X_{T\cup T'}$ and $\card{T\cup T'}\le\card T+\card{T'}$; extend
bilinearly. (e) For $g=X_T$, $g\circ\varphi$ is the product of the $\card T$ maps
$y\mapsto\varphi(y)_j$, $j\in T$, which lies in $\RMs K{\card T}\subseteq\RMs Kd$ by (d) and (c); extend
linearly. (f) By (a), $g=\sum_Tc_TX_T$ with $c_T=0$ for $\card T>d$. Since $X_T(\ind U)=1$ exactly when
$T\subseteq U$, the hypothesis reads $\sum_{V\subseteq U}c_V=0$ for $\card U\le d$, and induction on
$\card U$ gives $c_U=0$ for every $U$ with $\card U\le d$; so $g=0$.

(ii) Induct on $n$. If $b=0$, then $g$ is a nonzero constant and equals $1$ on all of $\V n$. If $n=0$, the
single point is counted. Otherwise write $x=(x_0,y)$ with $y\in\V{n-1}$ and $g_a(y)=g(a,y)$. By (i)(e),
$g_0,g_1\in\RMs{\nset{n-1}}b$, and $g_0+g_1\in\RMs{\nset{n-1}}{b-1}$, since for a monomial the sum is
$X_{T\setminus\{0\}}$ if $0\in T$ and $0$ otherwise. If $g_0,g_1\ne0$, induction gives
$2^{n-1}\le2^b\card{\{g_a=1\}}$ for $a=0,1$, and adding gives the claim. If $g_0=0$, then
$0\ne g_1=g_0+g_1\in\RMs{\nset{n-1}}{b-1}$ and induction gives $2^{n-1}\le2^{b-1}\card{\{g_1=1\}}$;
the case $g_1=0$ is symmetric.
\end{proof}

\begin{lemma}\label{lem:agreement}
Let $n,q,d,t\in\N$, let $Q_k\in\RMs{\nset n}d$ for $k\in\nset q$, let $B\colon\V t\to\V n$ be linear
and $x_0\in\V n$. Then
\[
 2^n\le2^{d(q\RM td)}\,\card{\{x\in\V n:Q_k(x+Bz)=Q_k(x_0+Bz)\text{ for all }k\in\nset q,\ z\in\V t\}}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal T=\{T\subseteq\nset t:\card T\le d\}$; counting by size, $\card{\mathcal T}=\RM td$.
Put
\[
 h(x)=\prod_{k\in\nset q}\ \prod_{T\in\mathcal T}\bigl(1+Q_k(x+B\ind T)+Q_k(x_0+B\ind T)\bigr).
\]
Each factor lies in $\RMs{\nset n}d$ by \cref{lem:poly}(i)(e) for the translation $x\mapsto x+B\ind T$,
and $h\in\RMs{\nset n}{d(q\RM td)}$ by (i)(d). A product over $\F$ equals $1$ if and only if every factor does.
At $x_0$ the two $Q_k$ terms of every factor coincide, so $h(x_0)=1$ and $h\ne0$. If $h(x)=1$, then for each
$k$ the map $z\mapsto Q_k(x+Bz)+Q_k(x_0+Bz)$ lies in $\RMs{\nset t}d$ and vanishes at $\ind T$ for every
$T\in\mathcal T$, so it is zero by \cref{lem:poly}(i)(f); hence $Q_k(x+Bz)=Q_k(x_0+Bz)$ for all $z$.
The set $\{h=1\}$ therefore lies in the set of the statement, and \cref{lem:poly}(ii) with
$b=d(q\RM td)$ gives the bound.
\end{proof}

\begin{proof}[Proof of \cref{prop:cover}]
Let $C=\{x:P_i(x)=0\ \forall i\in\nset m\}$, $P_i\in\RMs{\nset n}d$ (\cref{lem:poly}(i)(a)),
$p=\card C/2^n\in(0,1]$, so $s=-\log_2p\ge0$, and $D(U)=\{x:x-c\notin U\ \forall c\in C\}$ for
$U\le\V n$; thus $D(0)=\V n\setminus C$, and $U$ covers $C$ if and only if $D(U)=\varnothing$.

(ii) If $U$ covers $C$, then $(c,u)\mapsto c+u$ maps $C\times U$ onto $\V n$, so
$2^n\le\card C\,2^{\dim U}$; take $\log_2$.

(iii) This is \cref{lem:explicit-dim}(ii), as $s\ge0$.

(i) By induction on $t$, from $U=0$, some $U$ with $\dim U\le t$ has $\card{D(U)}/2^n\le(1-p)^{2^t}$.
Given $U$ and $D=D(U)$, the sum over $v\in\V n$ of $\card{\{x\in D:x+v\in D\}}$ is $\card D^2$, so
some $v$ has $2^n\card{\{x\in D:x+v\in D\}}\le\card D^2$. Put $U'=U+\spn\{v\}$, of dimension at most $\dim U+1$. Every
$x\in D(U')$ has $x\in D$ and $x+v\in D$, since $x+v-c\in U$ would give $x-c=(x+v-c)+v\in U'$. Hence
$\card{D(U')}/2^n\le(\card D/2^n)^2\le(1-p)^{2^{t+1}}$. For a subset $Y$ of a finite vector space and
uniform $v$ in the ambient vector space, Alon, Dietzfelbinger, Miltersen, Petrank and
Tardos~\cite[\S2.2, Lemma~2.1, p.~672]{ADMPT1999} compute the expected fraction of points outside
$Y\cup(v+Y)$ as the square of the fraction outside $Y$; in the proof of \cite[Theorem~6,
pp.~672--673]{ADMPT1999} they repeat this choice, so that after $i$ choices $Y$ plus the span of the
chosen vectors misses at most the fraction $\alpha^{2^i}$, $\alpha$ the fraction outside $Y$, and take
the quotient by that span to map a set of more than $t2^t/\log_2e$ vectors onto $\F^t$.

The second step of this proof bounds a nonempty uncovered set from below. Let $\Hc tds$ hold, take
such $U$ and suppose $x_0\in D(U)$. Let $k=\dim U\le t$ and let
$B\colon\V k\to\V n$ be linear with image $U$. The restrictions $Q_i(z)=P_i(x_0+Bz)$ lie in
$\RMs{\nset k}d$ by \cref{lem:poly}(i)(a),(e); choose linearly independent $Q_{a(l)}$, $l\in\nset q$,
spanning the span of all $Q_i$, so that $q\le\RM kd$ by \cref{lem:poly}(i)(b). \Cref{lem:agreement} for the
$P_{a(l)}$, $B$ and $x_0$ bounds the set $S$ of $x$ with
$P_{a(l)}(x+Bz)=P_{a(l)}(x_0+Bz)$ for all $l,z$ by $2^n\le2^{dq\RM kd}\card S$. Moreover
$S\subseteq D(U)$: if $x\in S$, $c\in C$ and $x-c=Bw$, then $c=x+B(-w)$ and
$Q_{a(l)}(-w)=P_{a(l)}(x+B(-w))=P_{a(l)}(c)=0$ for all $l$; evaluation at $-w$ is linear, so every
$Q_i(-w)=0$, that is, $x_0+B(-w)\in C$, while $x_0-(x_0+B(-w))=Bw\in U$, contrary to $x_0\in D(U)$.
Since $\RM kd\le\RM td=:R$ for $k\le t$,
\[
 2^n\le2^{dR^2}\card{D(U)}\le2^{dR^2}2^n(1-p)^{2^t}\le2^n\exp\bigl((\ln2)dR^2-2^tp\bigr),
\]
using $0\le1-p\le e^{-p}$. Hence $2^{t-s}=2^tp\le(\ln2)dR^2$, contrary to $\Hc tds$. So $D(U)=\varnothing$.
\end{proof}

\begin{lemma}\label{lem:explicit-dim}
Let $d\in\N$ with $1\le d$.
\begin{enumerate}[label=(\roman*)]
\item If $t\in\N$ and $d\le t$, then $\RM td\le(et/d)^d$.
\item Let $s\in\R$ with $0\le s$, $u=2+s/d$ and $T=\ceilp{s+32d\log_2u}$. Then
$\RM Td\le(34eu)^d$, $(34eu)^d\le(68e)^d(1+s)^d$ and $\Hc Tds$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) With $v=d/t\in(0,1]$, $v^d\RM td\le(1+v)^t\le e^{vt}=e^d$. (ii) As $1\le\log_2u\le u-1$ and
$s=(u-2)d$, $d\le T$ and $T/d\le34u$; so (i) and $u\le2(1+s)$ give both bounds, and $\ln2\le1$,
$d\le2^d$, $2(34e)^2<2^{30}\le u^{30}$ give $(\ln2)d\RM Td^2<u^{32d}\le2^{T-s}$.
\end{proof}

\begin{corollary}\label{cor:quotients}
Let $n\in\N$ and $C\subseteq\V n$.
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$ with $1\le d$, let $C$ be a nonempty common zero set of degree at most $d$,
$s=n-\log_2\card C$ and $T=\ceilp{s+32d\log_2(2+s/d)}$. Then the least dimension $k$ of a subspace
covering $C$ satisfies $\ceilp s\le k\le\min(n,T)$.
\item For every subspace $U$ covering $C$ there is a linear surjection $\phi\colon\V n\to\V{n-\dim U}$
with kernel $U$ and $\phi(C)=\V{n-\dim U}$, and every linear surjection $\phi\colon\V n\to\V{n-\dim U}$
with kernel $U$ has $\phi(C)=\V{n-\dim U}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) As $C\ne\varnothing$, $\V n$ covers $C$, so $k$ exists and $k\le n$. By \cref{prop:cover}(iii) and (i)
some subspace of dimension at most $T$ covers $C$, so $k\le T$; by \cref{prop:cover}(ii), $s\le k$, and
$k\in\N$ gives $\ceilp s\le k$. (b) As $\dim(\V n/U)=n-\dim U$, the quotient map followed by an
isomorphism $\V n/U\to\V{n-\dim U}$ is a linear surjection with kernel $U$. For every linear surjection
$\phi$ with kernel $U$, $\phi(x)=\phi(y)$ if and only if $x-y\in U$; for $y=\phi(x)$ choose $c\in C$ with
$x-c\in U$, and then $\phi(c)=y$.
\end{proof}

\section{Degree bounds and the matching construction}\label{sec:degree}

Here the right sides have bounded Boolean degree. For degree one the min-rank determines the largest
number of solutions exactly. For degree at most $d$ the upper bounds turn a linear cover from
\cref{prop:cover} into a completion of small rank, and the lower bounds come from one family of
matrices.

\begin{corollary}\label{cor:affine}
Let $A$ be a partial matrix over $\F$ on $\nset m\times\nset n$. Every system $(M,f)$ for $A$ with every
$f_i$ of degree at most $1$ has $\card{\Sol(M,f)}\,2^{\mr(A)}\le2^n$, and some such system has
$\card{\Sol(M,f)}\,2^{\mr(A)}=2^n$.
\end{corollary}

\begin{proof}
As $f_i$ has degree at most $1$, $f_i(x)=u_i+\sum_jN_{ij}x_j$ for some $u\in\V m$ and
$N\in\F^{\nset m\times\nset n}$. If $A_{ij}$ is specified, $0$ and $e_j$ agree on $D_i$, so consistency
gives $N_{ij}=0$. Hence $M+N$ is a completion of $A$ and $\Sol(M,f)\subseteq\{x:(M+N)x=u\}$, a set that
is empty or a translate of the kernel of $M+N$, with at most $2^{n-\rank(M+N)}\le2^{n-\mr(A)}$
elements. For $f=0$ and a completion $M$ of rank $\mr(A)$, $\Sol(M,f)$ is the kernel of $M$, which has
$2^{n-\mr(A)}$ elements.
\end{proof}

\begin{definition}\label{def:intersection}
For $\ell,k\in\N$ let $\Sub\ell k$ be the set of $k$-subsets of $\nset\ell$. For $d\in\N$ let $\BI\ell d$
be the partial matrix over $\F$ on $\Sub\ell{2d-1}\times\Sub\ell{2d-1}$ with $\BI\ell d(S,T)=1$ if
$S=T$, $\BI\ell d(S,T)=0$ if $S\ne T$ and $\card{S\cap T}=d-1$, and $\BI\ell d(S,T)=\st$ otherwise.
\end{definition}

\begin{theorem}\label{thm:degree}
\textup{(a)} Let $d,m,n\in\N$ with $d\ge1$, let $A$ be a partial matrix over $\F$ on
$\nset m\times\nset n$, and let $(M,f)$ be a system for $A$ in which every $f_i$ has degree at most
$d$; put $L=\card{\Sol(M,f)}$. If $0<L$ and $s=n-\log_2L$, then $\mr(A)\le\RM td$ for every $t\in\N$
with $\Hc tds$, $\mr(A)\le(34e(2+s/d))^d$ and
\[
 L\le2^{\,n-\mr(A)^{1/d}/(51e)}.
\]
\textup{(b)} Let $a,\ell\in\N$, $d=2^a$, $A=\BI\ell d$ and $n=\binom\ell{2d-1}$. Then
$\card{\Sub\ell{2d-1}}=n$, the identity matrix $I$ is a completion of $A$,
$n\le\mr(A)\binom\ell{d-1}$ and $\mr(A)\le\binom\ell d$, and there is a family $f$ consistent with $A$,
with every $f_S$ of degree at most $d$, such that $2^{n-(\ell+1)(a+1)}\le\card{\Sol(I,f)}$ and, if
$4d\le\ell$, both $(\ell/(4d))^d\le\mr(A)$ and $2^{n-8d(1+a)\mr(A)^{1/d}}\le\card{\Sol(I,f)}$.

\textup{(c)} Let $a\in\N$, $d=2^a$, and let $\beta,c,R_0\in\R$ with $\beta>1/d$ and $c>0$. There are
$\ell\in\N$ and a family $f$ consistent with $\BI\ell d$, with every $f_S$ of degree at most $d$, such
that $I$ is a completion of $\BI\ell d$, $R_0\le\mr(\BI\ell d)$ and
$2^{n-c\,\mr(\BI\ell d)^\beta}<\card{\Sol(I,f)}$, where $n=\binom\ell{2d-1}$.
\end{theorem}

\begin{proof}[Proof of \cref{thm:degree}(a)]
Put $C=\Sol(M,f)$ and $P_i(x)=(Mx)_i+f_i(x)$. The linear form $x\mapsto(Mx)_i$ has degree at most
$1\le d$, so $P_i\in\RMs{\nset n}d$ by \cref{lem:poly}(i)(a),(c), and $x\in C$ if and only if
$P_i(x)=0$ for all $i$; thus $C$ is a common zero set of degree at most $d$.
If $A_{ij}$ is specified, $e_j+y$ and $y$ agree on $D_i$, so
\[
 P_i(e_j+y)=M_{ij}+P_i(y)\qquad(y\in\V n).\tag{$\dagger$}
\]

Let $0<L$ and $\Hc tds$. Then \cref{prop:cover} gives a subspace $U$ of dimension $k\le t$ with
$C+U=\V n$; let $B\colon\V k\to\V n$ be linear with image $U$. Covering $e_j$ gives $z_j\in\V k$ with
$e_j+Bz_j\in C$. Put $M'_{ij}=P_i(Bz_j)$. At a specified entry ($\dagger$) with $y=Bz_j$ gives
$0=M_{ij}+M'_{ij}$, so $M'$ is a completion of $A$. Row $i$ of $M'$ lists the values at the $z_j$ of
$z\mapsto P_i(Bz)$, which lies in $\RMs{\nset k}d$ by \cref{lem:poly}(i)(e); as all rows use the same
points, the row space lies in the image of $\RMs{\nset k}d$ under the linear map $g\mapsto(g(z_j))_j$,
and $\mr(A)\le\rank M'\le\RM kd\le\RM td$ by \cref{lem:poly}(i)(b). Since $L\le2^n$, $s\ge0$, and
\cref{lem:explicit-dim}(ii) gives $T=\ceilp{s+32d\log_2(2+s/d)}$ with $\Hc Tds$ and
$\RM Td\le(34e(2+s/d))^d$; the first assertion at $T$ gives the second.

For the count bound let $r=\mr(A)$. As $L=2^{n-s}$, it suffices to show $r^{1/d}\le51es$, and the case
$r=0$ is immediate. For $r=1$, \cref{thm:density}(i) gives $2L\le2^n$, so $s\ge1$ and
$r^{1/d}=1\le51es$. For $d=1$, \cref{cor:affine} gives $L\,2^r\le2^n$, so $r\le s\le51es$. For $d\ge2$
and $r\ge2$, \cref{thm:density}(i) gives $4L\le2^n$, so $s\ge2$; then $2+s/d\le2+s/2\le3s/2$, and the
second rank bound gives $r^{1/d}\le34e(2+s/d)\le51es$.
\end{proof}

Lubetzky and Stav~\cite[Section~2.3, equations~(8)--(9), pp.~7--8]{LubetzkyStav} take, for a prime
$p$, the graph on the subsets of a fixed size of a finite set in which two subsets are adjacent when
the size of their intersection is congruent to $-1$ modulo a power of $p$, and represent it over the
field with $p$ elements by the Gram matrix of an inclusion matrix, whose entries are binomial
coefficients of the sizes of the intersections; \cite[Claim~2.5, p.~9]{LubetzkyStav} show that the
min-ranks of a graph on $N$ vertices and of its complement, over any field, have product at least $N$.
Haviv~\cite[Definition~21 and Proposition~22, pp.~13:10--13:11]{Haviv} bounds by $\binom N{q-1}$, for a prime $p$,
the min-rank over the field with $p$ elements of the graph on the $k$-subsets of $\nset N$ in which two
subsets are joined when the size of their intersection is congruent to $j$ modulo a power $q$ of $p$,
for $j\le k\le N$, $q\le k+1$ and $k\equiv j$ modulo $q$, through \cite[Lemma~19, p.~13:9]{Haviv} on the
real rank of linear combinations of the matrices $\bigl(\binom{\card{S\cap T}}i\bigr)_{S,T}$, and
\cite[Lemma~5, p.~13:4]{Haviv} records that the min-ranks of an $N$-vertex graph and of its complement
have product at least $N$.

\begin{proof}[Proof of \cref{thm:degree}(b)]
The $(2d-1)$-subsets of $\nset\ell$ number $\binom\ell{2d-1}$, and $I$ is a completion as the specified
entries are $1$ exactly on the diagonal. Write $r=\mr(A)$.

By Lucas's congruence modulo the prime $2$,
$\binom mk\equiv\binom{m\bmod2}{k\bmod2}\binom{\fl{m/2}}{\fl{k/2}}\pmod2$ for all $m,k\in\N$. Induction
on $a$ gives $\binom md\equiv\fl{m/d}\pmod2$, and $\binom m{d-1}\equiv1\pmod2$ if $m\bmod d=d-1$ and
$\binom m{d-1}\equiv0\pmod2$ otherwise. For $a=0$ the two assertions are $\binom m1=m$ and $\binom m0=1$.
In the step from $d$ to $2d$, the congruence with $k=2d$ gives
$\binom m{2d}\equiv\binom{\fl{m/2}}d\equiv\fl{\fl{m/2}/d}=\fl{m/2d}$, and with $k=2d-1$ it gives
$\binom m{2d-1}\equiv(m\bmod2)\binom{\fl{m/2}}{d-1}$, which is odd exactly when $m$ is odd and
$\fl{m/2}\bmod d=d-1$, that is, when $m\bmod2d=(m\bmod2)+2(\fl{m/2}\bmod d)$ equals $2d-1$. As
$(2d-1)\bmod d=d-1$, $\fl{(2d-1)/d}=1$, $m\bmod d\ne d-1$ for $m\le2d-2$ with $m\ne d-1$, and
$\fl{m/d}\equiv\fl{(m\bmod2d)/d}\pmod2$, this gives, in $\F$,
\begin{equation}\label{eq:lucas}
 \tbinom{2d-1}{d-1}=\tbinom{2d-1}d=1,\quad
 \tbinom m{d-1}=0\text{ if }m+2\le2d,\ m\ne d-1,\quad
 \tbinom md=b\text{ if }b\in\{0,1\},\ m\bmod2d=db.
\end{equation}

For the lower rank estimate let $M$ be a completion of $A$ of rank $r$ (\cref{prop:dictionary}(a)). For
$K\in\Sub\ell{d-1}$ let $D_K$ be diagonal with $(D_K)_{SS}=1$ if $K\subseteq S$ and $0$ otherwise.
Counting the $K\subseteq S\cap T$ gives, in $\F$,
\[
 \Bigl(\sum_{K}D_KMD_K\Bigr)_{ST}=M_{ST}\binom{\card{S\cap T}}{d-1}.
\]
On the diagonal this is $1$ by \eqref{eq:lucas}. For $S\ne T$, $\card{S\cap T}\le2d-2$; if
$\card{S\cap T}=d-1$ then $M_{ST}=0$, and otherwise the binomial vanishes by \eqref{eq:lucas}. So the sum
is $I$, and as $\rank(D_KMD_K)\le\rank M$, subadditivity of rank gives $n\le\binom\ell{d-1}r$.

For the upper rank estimate let $W_{SK}=1$ if $K\subseteq S$ and $0$ otherwise, for $S\in\Sub\ell{2d-1}$,
$K\in\Sub\ell d$. Then $(WW^{\top})_{ST}=\binom{\card{S\cap T}}d$ in $\F$, which is $1$ for $S=T$ by
\eqref{eq:lucas} and $0$ where $\card{S\cap T}=d-1<d$. So $WW^\top$ is a completion and
$r\le\rank W\le\binom\ell d$.

For the growth of $r$ let $4d\le\ell$. Counting pairs $K\subseteq S$ with $\card K=d-1$, $\card S=2d-1$
in both orders gives $n\binom{2d-1}{d-1}=\binom\ell{d-1}\binom{\ell-d+1}d$; with $n\le r\binom\ell{d-1}$
and $\binom\ell{d-1}>0$ this gives $\binom{\ell-d+1}d\le r\binom{2d-1}{d-1}$. Further
$d!\binom{\ell-d+1}d\ge(\ell-2d+2)^d\ge(\ell/2)^d$ and
$d!\binom{2d-1}{d-1}=d!\binom{2d-1}d\le(2d)^d$, so
\[
 \Bigl(\frac\ell{4d}\Bigr)^d=\frac{(\ell/2)^d}{(2d)^d}\le
 \frac{\binom{\ell-d+1}d}{\binom{2d-1}{d-1}}\le r.
\]

For the decoder write $\lift y\in\{0,1\}$ for the lift of a bit $y$ and
$\resid z{2d}\in\{0,\dots,2d-1\}$ for the least nonnegative representative of a residue $z$ modulo $2d$.
All differences inside these residue brackets are computed modulo $2d$. The argument of the binomial
coefficient defining the decoder is then formed by ordinary addition and multiplication of natural
numbers. By the congruence $\binom md\equiv\fl{m/d}\pmod2$ above, $\binom md\bmod2$ is the binary digit of $m$ of place value $d=2^a$ and
depends only on $m\bmod2d$; the decoder uses this to read one binary digit of a weighted count of
bits, and this is why the record below is kept modulo $2d$. For $x\in\F^{\Sub\ell{2d-1}}$ the record
$\omega(x)=(\omega_{\mathrm{tot}},(\omega_p)_{p\in\nset\ell})\in(\Z/2d)\times(\Z/2d)^{\nset\ell}$ has
$\omega_{\mathrm{tot}}=\sum_T\lift{x_T}$ and $\omega_p=\sum_{T\ni p}\lift{x_T}$. For any $\omega$ in this
set and $S,T\in\Sub\ell{2d-1}$ put
\[
 b_S=\resid{\textstyle\sum_{p\in S}\omega_p-(d-1)\omega_{\mathrm{tot}}}{2d},\qquad
 c_{ST}=\resid{d-1-\card{S\cap T}}{2d},
\]
and
\[
 f^\omega_S(x)=\binom{b_S+\sum_{T\in D_S}c_{ST}\lift{x_T}}d\bmod2 .
\]
Each $f^\omega_S$ reads only the $x_T$ with $T\in D_S$, so the family $f^\omega$ is consistent with
$A$. It has degree at most $d$: for natural $c_0$ and $c_T$, the map
$x\mapsto\binom{c_0+\sum_{T\in E}c_T\lift{x_T}}j\bmod2$ lies in $\RMs{\Sub\ell{2d-1}}j$ for every $j$, by
induction on the finite set $E$, starting from a constant and using
$\binom{u+v}j=\sum_{p+q=j}\binom up\binom vq$ with $u=c_T\lift{x_T}$, where $\binom u0=1$ and
$\binom up=\binom{c_T}p\,x_T$ in $\F$ for $p>0$, together with \cref{lem:poly}(i)(c),(d); then
\cref{lem:poly}(i)(a) applies.

If $\omega=\omega(x)$, exchanging sums gives $\sum_{p\in S}\omega_p=\sum_T\card{S\cap T}\lift{x_T}$;
with $g_T=\card{S\cap T}-(d-1)$ the argument of the binomial in $f^\omega_S(x)$ is congruent modulo
$2d$ to $\sum_Tg_T\lift{x_T}-\sum_{T\in D_S}g_T\lift{x_T}=\sum_{T\notin D_S}g_T\lift{x_T}$. For
$T\notin D_S$, $T\ne S$, the entry is a specified zero, so $g_T=0$, and $g_S=d$. The argument is
therefore $d\lift{x_S}$ modulo $2d$, and \eqref{eq:lucas} with $b=\lift{x_S}$ gives
$f^{\omega(x)}_S(x)=x_S$. Of the $(2d)^{\ell+1}=2^{(a+1)(\ell+1)}$ records some $\omega$ is the record
of at least $2^{n-(\ell+1)(a+1)}$ vectors $x$, and all of them satisfy $Ix=f^\omega(x)$, that is, lie in
$\Sol(I,f^\omega)$. Put $f=f^\omega$. If $4d\le\ell$, the $d$-th root of $(\ell/(4d))^d\le r$ gives
$\ell\le4d\,r^{1/d}$, and $\ell+1\le2\ell$, so $(\ell+1)(a+1)\le8d(1+a)r^{1/d}$ and the same $f$
satisfies the second bound.
\end{proof}

\begin{proof}[Proof of \cref{thm:degree}(c)]
As $\beta>1/d$ and $c>0$, there is $K\in\N$ with $K\ge\max(R_0,1)$ and $c\,K^{\beta-1/d}>8d(1+a)$. Put
$\ell=4dK$ and take $f$ from (b), with $I$ a completion of $\BI\ell d$. Then
$r=\mr(\BI\ell d)\ge(\ell/(4d))^d=K^d\ge K\ge R_0$, so
$c\,r^\beta=c\,r^{\beta-1/d}r^{1/d}\ge c\,K^{\beta-1/d}r^{1/d}>8d(1+a)r^{1/d}$ and
$2^{n-cr^\beta}<2^{n-8d(1+a)r^{1/d}}\le\card{\Sol(I,f)}$.
\end{proof}

\begin{corollary}\label{cor:decoder}
Let $a\in\N$, $d=2^a$, and for $\ell\in\N$ put $n_\ell=\binom\ell{2d-1}$ and $r_\ell=\mr(\BI\ell d)$; let
$f^\omega$, for $\omega\in(\Z/2d)\times(\Z/2d)^{\nset\ell}$, be the family defined in the proof of
\cref{thm:degree}(b).
\begin{enumerate}[label=(\alph*)]
\item For every $\ell\in\N$ some $\omega$ has $2^{n_\ell-\ell(a+1)}\le\card{\Sol(I,f^\omega)}$.
\item If $4d\le\ell$, then $(27\ell/(64d))^d\le r_\ell$, and some $\omega$ has
$2^{n_\ell-(64/27)d(1+a)r_\ell^{1/d}}\le\card{\Sol(I,f^\omega)}$.
\item For every real $\epsilon>0$ there is $\ell_0\in\N$ such that for every $\ell\ge\ell_0$ some
$\omega$ has
\[
 2^{\,n_\ell-((1+a)((2d-1)!/(d-1)!)^{1/d}+\epsilon)\,r_\ell^{1/d}}\le\card{\Sol(I,f^\omega)}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For the record $\omega(x)$ of the proof of \cref{thm:degree}(b), exchanging sums gives
$\sum_p\omega_p=\sum_T\card T\lift{x_T}=(2d-1)\omega_{\mathrm{tot}}$, so
$\omega_{\mathrm{tot}}=-\sum_p\omega_p$ in $\Z/2d$. The records therefore lie in a set of
$(2d)^\ell=2^{\ell(a+1)}$ elements, some $\omega$ is the record of at least $2^{n_\ell-\ell(a+1)}$
vectors $x$, and these lie in $\Sol(I,f^\omega)$ as shown there.

(b) Write $d^{\overline d}=d(d+1)\cdots(2d-1)$ and $m^{\underline d}=m(m-1)\cdots(m-d+1)$. The count
of pairs in the proof of \cref{thm:degree}(b), multiplied by $d!$, reads
$d^{\overline d}n_\ell=(\ell-d+1)^{\underline d}\binom\ell{d-1}$. Induction on $d$ gives
$27^dd^{\overline d}\le16^d(3d+1)^{\underline d}$, and comparing the factors $\ell(3d+1-i)\le
4d(\ell-d+1-i)$ for $i<d$, valid as $4d\le\ell$, gives
$\ell^d(3d+1)^{\underline d}\le(4d)^d(\ell-d+1)^{\underline d}$. Together,
$(27\ell)^d\binom\ell{d-1}\le(64d)^dn_\ell\le(64d)^dr_\ell\binom\ell{d-1}$ by \cref{thm:degree}(b),
which gives the first bound. Its $d$-th root is $\ell\le(64/27)d\,r_\ell^{1/d}$, and (a) gives the second.

(c) As $(\ell-2d+2)^d\le(\ell-d+1)^{\underline d}$ for $\ell\ge2d-2$ and
$d^{\overline d}=(2d-1)!/(d-1)!$, the identity in (b) and $n_\ell\le r_\ell\binom\ell{d-1}$ give
$\ell\le2(d-1)+((2d-1)!/(d-1)!)^{1/d}r_\ell^{1/d}$. For
$\ell\ge4d+128(d-1)d(a+1)/(27\epsilon)$, (b) gives $2(d-1)(a+1)\le\epsilon r_\ell^{1/d}$, so
$\ell(a+1)\le((1+a)((2d-1)!/(d-1)!)^{1/d}+\epsilon)r_\ell^{1/d}$, and (a) applies.
\end{proof}

\section{Uniform loads on all cosets}\label{sec:hash}

For $B=(v_0,\dots,v_{t-1})\in\V n^t$ and $u\in\V t$ put $Bu=\sum_{j\in\nset t}u_jv_j$; for $v\in\V n$,
$(v,B)\in\V n^{t+1}$ is the tuple $(v,v_0,\dots,v_{t-1})$, and $\varnothing$ is the tuple with $t=0$.
For $D\subseteq\V n$ and $x\in\V n$, $\lambda\in\R$, put
\[
 \begin{gathered}
 \hit_D(B,x)=\card{\{u\in\V t:x+Bu\in D\}},\quad \mu_D=2^t\,\frac{\card D}{2^n},\quad
 Z_D(B,x)=\hit_D(B,x)-\mu_D,\\
 \Phi_D(\lambda,B)=\ln\Bigl(2^{-n}\sum_{x\in\V n}e^{\lambda Z_D(B,x)}\Bigr),
 \end{gathered}
\]
hits being counted with multiplicity.

Kumar~\cite[Theorem~7, p.~10]{Kumar} bounds the expected logarithmic moment
$\ln\E_ye^{\lambda(L_y-\mu)}$ of the fibre loads $L_y$, with mean $\mu$, of a uniform linear map by
$\mu(e^\lambda-\lambda-1)$, sampling the kernel one vector at a time, and Jaber, Kumar and
Zuckerman~\cite[Lemma~3, p.~7]{JaberKumarZuckerman} show that the potential
$\E_x\beta^{\card{(x+W)\cap S}}$ of a set $S$ at most squares in expectation when a new direction is
drawn outside the span $W$ of the earlier ones. Results on loads under uniform linear maps and
surjections are compared with \cref{thm:hashing} in the introduction. In \cref{lem:moment} tuples are
sampled with replacement; \cref{thm:hashing} samples a uniform subspace of prescribed dimension.

\begin{lemma}\label{lem:moment}
Let $D\subseteq\V n$, $t\in\N$ and $\lambda\in\R$.
\begin{enumerate}[label=(\alph*)]
\item $\Phi_D(\lambda,B)\ge0$ for every $B\in\V n^t$, and
$\sum_{B\in\V n^t}\Phi_D(\lambda,B)\le2^{(n+1)t}\,\Phi_D(\lambda,\varnothing)$.
\item If $\card\lambda\le1$, then $\Phi_D(\lambda,\varnothing)\le(\card D/2^n)\lambda^2$.
\item If $a,\gamma>0$, $\card\lambda\le1$ and $\mu_D\lambda^2=\gamma a$, then at most $\gamma\,2^{nt}$
tuples $B\in\V n^t$ satisfy $\Phi_D(\lambda,B)>a$.
\item For all $c\in\R$ and $B\in\V n^t$, at most $2^ne^{\Phi_D(\lambda,B)-c}$ points $x\in\V n$
satisfy $\lambda Z_D(B,x)>c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $E_B=\sum_xe^{\lambda Z_D(B,x)}$. Translating by $Bu$ for each $u$ gives
$\sum_x\hit_D(B,x)=2^t\card D$, so $\sum_xZ_D(B,x)=0$, and $1+z\le e^z$ gives $E_B\ge2^n$, that is
$\Phi_D(\lambda,B)\ge0$. Since $Z_D((v,B),x)=Z_D(B,x)+Z_D(B,x+v)$, the bijection
$(x,v)\mapsto(x,x+v)$ gives $\sum_vE_{(v,B)}=E_B^2$. By concavity of $\ln$,
$2^{-n}\sum_v\Phi_D(\lambda,(v,B))\le\ln(2^{-2n}E_B^2)=2\Phi_D(\lambda,B)$, so prepending a vector at
most doubles the mean of $\Phi_D$ over tuples, and induction on $t$ proves (a). (b) With
$p=\card D/2^n$, $Z_D(\varnothing,x)=\ind D(x)-p$, so
$e^{\Phi_D(\lambda,\varnothing)}=e^{-\lambda p}(1+p(e^\lambda-1))$; then $\ln y\le y-1$ and
$e^\lambda-1-\lambda\le\lambda^2$ for $\card\lambda\le1$ give the claim. (c) By (a) and (b), $a$ times
the number of such $B$ is at most
$2^{(n+1)t}\Phi_D(\lambda,\varnothing)\le2^{nt}\mu_D\lambda^2=\gamma a\,2^{nt}$; divide by $a>0$.
(d) Each such $x$ contributes more than $e^c$ to $E_B=2^ne^{\Phi_D(\lambda,B)}$.
\end{proof}

\begin{lemma}\label{lem:compress}
Let $m,q,d\in\N$ and $P_0,\dots,P_{m-1}\colon\V n\to\F$. For a matrix $\rho\in\F^{\nset q\times\nset m}$
and $k\in\nset q$ write $(\rho P)_k=\sum_{i\in\nset m}\rho_{ki}P_i$.
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a finite set and $y_w\in\V n$ ($w\in S$), each with some $P_i(y_w)\ne0$. Then some $\rho\in\F^{\nset q\times\nset m}$ satisfies
$2^q\,\card{\{w\in S:(\rho P)_k(y_w)=0\ \forall k\in\nset q\}}\le\card S$.
\item If every $P_i$ has degree at most $d$, then so has $(\rho P)_k$ for every $\rho$ and $k$.
\item If every $P_i$ has degree at most $d$ and $C=\{x:P_i(x)=0\ \forall i\in\nset m\}$, then for every
$b\in\N$ there are $Q_0,\dots,Q_{b-1}\colon\V n\to\F$ of degree at most $d$ such that
$C'=\{x:Q_k(x)=0\ \forall k\in\nset b\}$ satisfies $C\subseteq C'$ and
$\card{C'}\,2^b\le\card C\,2^b+2^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $a\ne0$ in $\V m$, translation along a coordinate with $a_j=1$ swaps the two level sets of
$\alpha\mapsto\sum_i\alpha_ia_i$, so $2^q\card{\{\rho:\rho a=0\}}=2^{mq}$ over the $q$ rows; summing
over $w\in S$ with $a=(P_i(y_w))_i$, choose $\rho$ at most the average. (b) By \cref{def:degree} the
maps of degree at most $d$ form the $\F$-linear span of the monomials $\prod_{j\in T}x_j$ with
$\card T\le d$, which contains every linear combination of its members. (c) Take $Q=\rho P$ from (a)
with $q=b$, $S=\V n\setminus C$, $y_w=w$; then $C\subseteq C'$, and $C'\setminus C$ has at most
$2^n/2^b$ points.
\end{proof}

The two tails in the proof of \cref{thm:hashing} compress differently: in the lower tail the moment is
that of $C$, so $t+1$ tests chosen by (a) after $B$ and a deviating translate are fixed need only cut
out $C$ on that translate, while in the upper tail agreement of the tests must preserve hits, so the
moment is taken for the set $C'$ of (c), fixed before $B$ is sampled.

\begin{theorem}\label{thm:hashing}
Let $n,d,t\in\N$ and $\epsilon,\delta\in\R$ with $1\le d$, $0<\epsilon\le1/2$ and $0<\delta\le1/2$, and
let $C\subseteq\V n$ be a nonempty common zero set of degree at most $d$. Put $s=n-\log_2\card C$ and
assume
\[
 s+32\bigl(d\log_2(2+s/d)+\log_2(1/\epsilon)+\log_2(1/\delta)\bigr)\le t\le n .
\]
Then the number of subspaces $U\le\V n$ with $\dim U=t$ such that some $x\in\V n$ violates
\[
 (1-\epsilon)\,2^{t-s}\le\card{\{c\in C:c-x\in U\}}\le(1+\epsilon)\,2^{t-s}
\]
is at most $\delta$ times the number of all subspaces $U\le\V n$ with $\dim U=t$.
\end{theorem}

The conclusion of \cref{thm:hashing} also holds without the hypothesis $1\le d$ and with the
hypothesis on $t$ replaced by $t\le n$ and $128(\ln2)\,d\,(t+1+b)\RM td<2^{t-s}\delta\epsilon^2$, where
$b=\ceilp{s+\log_2(8/\epsilon)}$; this is the margin on which the following proof rests.

\begin{proof}
Let $C=\{x:P_i(x)=0\ \forall i\in\nset m\}$ with $P_i$ of degree at most $d$. Since
$0<\card C\le2^n$, $s\ge0$, and $\mu:=2^{t-s}=2^t\card C/2^n=\mu_C$. Put $R=\RM td$, $\gamma=\delta/8$
and $b=\ceilp{s+\log_2(8/\epsilon)}$. The proof rests on the margin
\[
 (\ln2)\,d\,(t+1+b)\,R<\gamma\epsilon^2\mu/16 ,
\]
that is, $128(\ln2)d(t+1+b)R<\mu\delta\epsilon^2$, which is proved from the hypothesis on $t$ at the
end. Two deterministic implications show that a tuple of small logarithmic moment has every load in
the interval: \cref{lem:agreement} turns one deviating base point into at least $2^{n-dqR}$ base points whose
deviation, for $C$ in the lower tail and for $C'$ in the upper tail, is at least as large, $q$ being the
number of tests used, and \cref{lem:moment}(d) bounds the number of such points for a tuple of small
moment. \Cref{lem:moment}(c) then counts the tuples of large moment.

Apply \cref{lem:compress}(c) once, with this $b$, to obtain $Q_0,\dots,Q_{b-1}$ and $C'\supseteq C$.
From $2^b\ge2^s\,8/\epsilon$ and $2^n=2^s\card C$ we get $2^n\le(\epsilon/8)\card C\,2^b$, hence
$\card{C'}\le(1+\epsilon/8)\card C$; with $\mu'=\mu_{C'}$, $\mu\le\mu'\le(1+\epsilon/8)\mu$. Put
$\lambda_1=-\gamma\epsilon/2$, $a_1=\gamma\epsilon^2\mu/4$, $\lambda_2=\gamma\epsilon/4$ and
$a_2=\gamma\epsilon^2\mu'/16$. Since $\gamma\epsilon\le1/32$, both $\card{\lambda_j}\le1$, and
$\mu\lambda_1^2=\gamma a_1$, $\mu'\lambda_2^2=\gamma a_2$ with $a_1,a_2>0$.

Lower tail: if $B\in\V n^t$ has $\Phi_C(\lambda_1,B)\le a_1$, then $\hit_C(B,x)\ge(1-\epsilon)\mu$ for
all $x$. Suppose $\hit_C(B,x_0)<(1-\epsilon)\mu$. Let $S=\{z\in\V t:x_0+Bz\notin C\}$, so
$\card S\le2^t$ and every $z\in S$ has some $P_i(x_0+Bz)\ne0$. \Cref{lem:compress}(a), (b) with
$q=t+1$ and $y_z=x_0+Bz$ give $\rho$ with
$2^{t+1}\card{\{z\in S:(\rho P)_k(x_0+Bz)=0\ \forall k\}}\le2^t$, so this set is empty. The local tests
$T_k=(\rho P)_k$, $k\in\nset{t+1}$, have degree at most $d$, and on the translate
$x_0+\{Bz:z\in\V t\}$ they cut out exactly $C$. Let
\[
 X=\{x\in\V n:T_k(x+Bz)=T_k(x_0+Bz)\text{ for all }k\in\nset{t+1},\ z\in\V t\}.
\]
\Cref{lem:agreement}, for these $t+1$ functions and the linear map $z\mapsto Bz$, gives
$2^n\le2^{d(t+1)R}\card X$. Hits pass from $x\in X$ to $x_0$: if $x+Bz\in C$, then all $P_i$, hence all
$T_k$, vanish at $x+Bz$, so $T_k(x_0+Bz)=0$ for all $k$, so $z\notin S$ and $x_0+Bz\in C$. Thus
$\hit_C(B,x)\le\hit_C(B,x_0)<(1-\epsilon)\mu$ and $\lambda_1Z_C(B,x)>\gamma\epsilon^2\mu/2=2a_1$ for
all $x\in X$. By \cref{lem:moment}(d) with $c=2a_1$, $\card X\le2^ne^{-a_1}$. The two fractions
$\card X/2^n\ge2^{-d(t+1)R}$ and $\card X/2^n\le e^{-a_1}$ give $a_1\le d(t+1)R\ln2$, whereas the
margin gives $d(t+1)R\ln2<\gamma\epsilon^2\mu/16<a_1$.

Upper tail: if $B\in\V n^t$ has $\Phi_{C'}(\lambda_2,B)\le a_2$, then $\hit_C(B,x)\le(1+\epsilon)\mu$
for all $x$. Suppose $\hit_C(B,x_0)>(1+\epsilon)\mu$. As $(1+\epsilon/2)(1+\epsilon/8)\le1+\epsilon$, we
have $(1+\epsilon/2)\mu'\le(1+\epsilon)\mu$, and $\hit_{C'}(B,x_0)\ge\hit_C(B,x_0)$ because
$C\subseteq C'$; so $Z_{C'}(B,x_0)>\epsilon\mu'/2$. Let $X'$ be the set of $x$ with
$Q_k(x+Bz)=Q_k(x_0+Bz)$ for all $k\in\nset b$ and $z\in\V t$; \cref{lem:agreement} with $b$ functions
gives $2^n\le2^{dbR}\card{X'}$. For $x\in X'$, $x+Bz\in C'$ if and only if $x_0+Bz\in C'$, so all hits
of $C'$ are preserved: $\hit_{C'}(B,x)=\hit_{C'}(B,x_0)$ and
$\lambda_2Z_{C'}(B,x)>\gamma\epsilon^2\mu'/8=2a_2$. By \cref{lem:moment}(d),
$\card{X'}\le2^ne^{-a_2}\le2^ne^{-\gamma\epsilon^2\mu/16}$, whence $\gamma\epsilon^2\mu/16\le dbR\ln2$,
against the margin.

Counting: by \cref{lem:moment}(c) the sets $\mathcal B_1=\{B:\Phi_C(\lambda_1,B)>a_1\}$ and
$\mathcal B_2=\{B:\Phi_{C'}(\lambda_2,B)>a_2\}$ of tuples in $\V n^t$ have at most $\gamma2^{nt}$
members each, and by the two tails every $B\notin\mathcal B_1\cup\mathcal B_2$ satisfies
$(1-\epsilon)\mu\le\hit_C(B,x)\le(1+\epsilon)\mu$ for all $x$. It remains to pass from tuples to
subspaces. If $B$ is linearly independent, $u\mapsto x+Bu$ maps the hit parameters injectively onto
$\{c\in C:c-x\in\spn B\}$, so $\hit_C(B,x)=\card{\{c\in C:c-x\in\spn B\}}$. The number
$\prod_{i\in\nset t}(2^n-2^i)$ of linearly independent $B\in\V n^t$ is at least $2^{nt}/4$: for $t=0$
there is one tuple, which is independent; for $1\le t\le n$ separate the last factor
$1-2^{t-1-n}\ge\frac12$ of $\prod_{i\in\nset t}(1-2^{i-n})$ and apply
$\prod_i(1-a_i)\ge1-\sum_ia_i$ to the preceding factors, whose sum is
$(2^{t-1}-1)/2^n\le\frac12$. The linearly independent tuples spanning a given $t$-dimensional $U$
are its $k_t=\prod_{i\in\nset t}(2^t-2^i)>0$ ordered bases, so for every property $\mathcal P$ of
subspaces the number of linearly independent $B$ with $\mathcal P(\spn B)$ is $k_t$ times the
number of $U\le\V n$ with $\dim U=t$ and $\mathcal P(U)$. Let $\mathcal P(U)$ say that some $x$
violates the bounds of the theorem. Every independent $B$ with $\mathcal P(\spn B)$ lies in
$\mathcal B_1\cup\mathcal B_2$, so there are at most $2\gamma2^{nt}=(\delta/4)2^{nt}$ of them, at most
$\delta$ times the number of independent tuples. Applied to $\mathcal P$ and to the trivial property,
the count by ordered bases turns this into the claim after cancelling $k_t$.

It remains to prove the margin. Put $u=2+s/d$, $L=\log_2u$, $E=\log_2(1/\epsilon)$,
$\Delta=\log_2(1/\delta)$ and $y=t-s$. As $u,1/\epsilon,1/\delta\ge2$, we have $L,E,\Delta\ge1$, and
$y\ge32(dL+E+\Delta)$; hence $t\ge y\ge d$. Since $\log_2(8/\epsilon)=3+E$, $b<s+4+E$ and
$t+1+b\le2t$. By $R\le(et/d)^d$ for $1\le d\le t$ and $\ln2<1$, $128(\ln2)d(t+1+b)R$ is below
$\Theta=256\,d\,t\,(et/d)^d$. With $r=t/d\ge1$ and $w=y/d\ge32$,
\[
 \log_2\Theta=8+2\log_2d+(d+1)\log_2r+d\log_2e .
\]
Now $r=s/d+w\le u(1+w)$, so $0\le\log_2r\le L+\log_2(1+w)$; further $\log_2(1+w)\le w/4$, from
$1+w\le(1+w/16)^4$ and $\log_2v\le v-1$ for $v\ge2$; $\log_2d\le d$ and $\log_2e\le3/2$, from
$e\le2\sqrt2$. As $d\ge1$, these give $(d+1)\log_2r\le2dL+2d\log_2(1+w)\le2dL+y/2$ and
\[
 \log_2\Theta\le8+\tfrac72d+2dL+\tfrac y2\le y-\Delta-2E=\log_2(2^y\delta\epsilon^2),
\]
the second step by $y/2\ge16(dL+E+\Delta)$ and $14dL\ge14d\ge8+\tfrac72d$. Thus
$128(\ln2)d(t+1+b)R<\Theta\le\mu\delta\epsilon^2$.
\end{proof}

Under the hypotheses of \cref{thm:hashing}, since $\delta<1$ and subspaces of dimension $t\le n$
exist, some $U\le\V n$ with $\dim U=t$ has the property that every linear surjection
$\phi\colon\V n\to\V{n-t}$ with kernel $U$ satisfies $\phi(C)=\V{n-t}$ and
$(1-\epsilon)2^{t-s}\le\card{\{c\in C:\phi(c)=y\}}\le(1+\epsilon)2^{t-s}$ for every $y\in\V{n-t}$, as the
fibres of $\phi$ are the cosets $x+U$ and $(1-\epsilon)2^{t-s}>0$.

\begin{corollary}\label{cor:surjections}
Under the hypotheses of \cref{thm:hashing}, the number of linear surjections
$\phi\colon\V n\to\V{n-t}$ for which some $y\in\V{n-t}$ violates
$(1-\epsilon)2^{t-s}\le\card{\{c\in C:\phi(c)=y\}}\le(1+\epsilon)2^{t-s}$ is at most $\delta$ times the
number of all linear surjections $\V n\to\V{n-t}$.
\end{corollary}

\begin{proof}
For a linear surjection $\phi$ the fibre $\phi^{-1}(\phi(x))$ is $x+\ker\phi$ and $\dim\ker\phi=t$, so
$\phi$ violates the bounds if and only if $\ker\phi$ does in \cref{thm:hashing}. The surjections with a
given $t$-dimensional kernel $U$ correspond to the isomorphisms $\V n/U\to\V{n-t}$, equally many for
every $U$; multiply \cref{thm:hashing} by their number.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0162} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, of the Lake project \texttt{papers/P0051/lean} of \cite{li2026math}, which
restates the five propositions of the batch named below and proves the further statements, and of
Mathlib. A path such as \texttt{B0162/Statements/Main.lean} denotes
the file \path{batches/B0162/B0162/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0162}, and the names in it are relative to the namespace \texttt{B0162}; the five
propositions \path{SolutionDensityByMinRank}, \path{FaceMatrices}, \path{DegreeBound},
\path{LinearCover} and \path{UniformHashing} of that file lie in the namespace
\texttt{B0162.Statements}, and their proofs \path{R0396}, \path{R0397}, \path{R0398}, \path{R0399} and
\path{R0400} are in \texttt{B0162/Verify.lean}. A path such as \texttt{P0051/Theorems.lean} denotes the
file \path{papers/P0051/lean/P0051/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0051}. A path such as
\path{Mathlib/Combinatorics/SimpleGraph/Cayley.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0051/lean/lake-manifest.json}, and the names in it are
written in full.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{def:systems}] \path{PartialMatrix}, \path{IsCompletion}, \path{minRank}, \path{Consistent}, \path{solutions}, \path{canonicalCompletion}, in \path{B0162/Statements/Main.lean}
\item[\cref{def:graph}] \path{generatingSet}, \path{IsBroadcast}, \path{SimpleGraph.addCayley}, \path{SimpleGraph.IsNClique}, \path{SimpleGraph.CliqueFree}, \path{SimpleGraph.indepNum}, \path{SimpleGraph.Colorable}, in \path{B0162/Statements/Main.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Cayley.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Clique.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Coloring/Vertex.lean}
\item[\cref{def:degree}] \path{HasDegreeAtMost}, \path{reedMullerDim}, \path{IsCommonZeroSet}, in \path{B0162/Statements/Main.lean}
\item[\cref{prop:dictionary}] \path{minRank_le}, \path{exists_rank_eq_minRank}, \path{zero_notMem_generatingSet}, \path{adj_iff}, \path{mulVec_apply_eq}, \path{solutions_independent}, \path{exists_solutions_superset}, \path{card_mul_card_le}, \path{linear_solutions}, \path{cor_max_solutions}, \path{cor_independent_subspace}, \path{cor_isBroadcast_iff}, in \path{B0162/Basic.lean}, \path{B0162/LinearSolutions.lean}, \path{P0051/Optima.lean}, \path{P0051/Faces.lean}
\item[\cref{thm:density}] \path{SolutionDensityByMinRank}, \path{R0396}, \path{lower_side}, \path{minRank_le_one}, \path{min_rank_does_not_bound}, \path{firstRows}, \path{minRank_firstRows_succ_le}, \path{exists_eq_of_steps}, \path{thm_density}, \path{cor_extremal_zero}, \path{cor_extremal_one}, \path{cor_extremal_ge_two}, \path{cor_extremal_two}, \path{solutionDensities}, \path{cliqueNumbers}, \path{SimpleGraph.cliqueNum}, in \path{B0162/Statements/Main.lean}, \path{B0162/Verify.lean}, \path{B0162/LowerSide.lean}, \path{B0162/MinRankDoesNotBound.lean}, \path{P0051/Theorems.lean}, \path{P0051/Optima.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Clique.lean}
\item[\cref{def:faces}] \path{alternatingTwist}, \path{signRunCount}, \path{FaceRow}, \path{FaceCol}, \path{IsOnFace}, \path{faceMatrix}, \path{facePattern}, \path{faceMatrix_eq}, \path{alternation}, \path{firstSign}, \path{hammingNorm}, in \path{B0162/Statements/Main.lean}, \path{B0162/FacePattern.lean}, \path{B0162/SignChanges.lean}, \path{Mathlib/InformationTheory/Hamming.lean}
\item[\cref{lem:opposite-spans}] \path{two_mul_rank_ge_of_labelling}, \path{two_mul_minRank_ge_of_labelling}, \path{faceSpan_properties}, \path{faceSpan_anti}, \path{octahedral_tucker}, in \path{B0162/FaceRankLower.lean}, \path{B0162/OctahedralTucker.lean}
\item[\cref{lem:lifting}] \path{exists_solutions_card_ge_facePattern}, \path{exists_solutions_ball_facePattern}, \path{vertexMatrixWithParity_surjective}, \path{card_hammingNorm_le}, \path{vertexMatrix_mulVec_eq_one}, \path{add_notMem_generatingSet}, \path{colorable_facePattern}, \path{exists_cover_translates}, \path{sum_choose_ge}, in \path{B0162/FaceDensity.lean}, \path{B0162/FacePattern.lean}, \path{B0162/FaceColouring.lean}, \path{B0162/BinomialTail.lean}
\item[\cref{prop:faces}] \path{FaceMatrices}, \path{R0397}, \path{face_matrices}, \path{log_over_log_log}, \path{card_faceCol_cube_le}, \path{card_faceCol}, \path{alternation_mono}, \path{firstSign_eq_of_alternation_eq}, \path{two_mul_minRank_ge_alternation}, \path{minRank_faceMatrix_le}, \path{le_alternation_update}, \path{finrank_add_minRank_le_of_fintype}, \path{minRank_le_of_isBroadcast_of_fintype}, \path{four_mul_sum_choose_ge}, \path{thm_faces}, \path{cor_face_order}, \path{pow_self_le_card_faceCol}, \path{faceDensities}, \path{faceDensity}, \path{cor_face_density_bounds}, \path{cor_face_density}, \path{cor_face_messages}, \path{exists_isBroadcast_of_colorable}, \path{exists_isBroadcast_bits_of_colorable}, \path{four_mul_card_solutions_le}, in \path{B0162/Statements/Main.lean}, \path{B0162/Verify.lean}, \path{B0162/FaceTheorems.lean}, \path{B0162/SignChanges.lean}, \path{B0162/FaceMatrices.lean}, \path{B0162/FaceColouring.lean}, \path{B0162/BinomialTail.lean}, \path{P0051/Theorems.lean}, \path{P0051/Faces.lean}, \path{P0051/Optima.lean}
\item[\cref{cor:face-colouring}] \path{cor_binomial_tail}, \path{wallis_centralBinom}, \path{centralBinom_sq_mul_pi_le}, \path{choose_middle_sq_mul_pi_le}, \path{choose_middle_mul_sqrt_le_pi}, \path{cor_face_colouring}, \path{exists_translates_uncovered_le_card}, \path{exists_cover_translates_of_lt}, \path{sqrt_two_div_pi_le}, \path{cover_condition}, \path{two_pow_le_sum_choose}, \path{colorable_facePattern}, \path{Real.Wallis.W_eq_factorial_ratio}, \path{Real.Wallis.le_W}, in \path{P0051/Corollaries.lean}, \path{P0051/Colouring.lean}, \path{B0162/BinomialTail.lean}, \path{B0162/FaceColouring.lean}, \path{Mathlib/Analysis/Real/Pi/Wallis.lean}
\item[\cref{cor:extremal}] \path{cor_density_bound}, \path{cor_no_exponential_bound}, in \path{P0051/Optima.lean}
\item[\cref{prop:cover}] \path{LinearCover}, \path{R0399}, \path{linear_cover}, \path{two_rpow_sub_logb}, \path{sub_logb_nonneg}, \path{sub_logb_le_finrank}, \path{sumsetComplement}, \path{sumsetComplement_eq_empty_iff}, \path{card_sumsetComplement_bot}, \path{card_sumsetComplement_sup_le}, \path{sum_card_filter_add_mem}, \path{exists_card_filter_add_mem_le}, \path{exists_submodule_card_sumsetComplement_le}, \path{two_pow_le_mul_card_sumsetComplement}, \path{exists_linearMap_range_eq}, \path{reedMullerDim_mono}, \path{exists_cover_of_lt}, \path{card_le_card_mul_of_cover}, \path{thm_cover}, in \path{B0162/Statements/Main.lean}, \path{B0162/Verify.lean}, \path{B0162/LinearCoverBound.lean}, \path{B0162/LinearCover.lean}, \path{P0051/Theorems.lean}
\item[\cref{lem:poly}] \path{reedMuller}, \path{monomialFunction}, \path{indicatorVector}, \path{hasDegreeAtMost_iff}, \path{finrank_reedMuller_le}, \path{reedMuller_mono}, \path{mul_mem}, \path{comp_mem}, \path{eq_zero_of_mem_reedMuller_of_vanishes}, \path{two_pow_le_mul_card}, in \path{B0162/AlgebraicNormalForm.lean}
\item[\cref{lem:agreement}] \path{two_pow_le_mul_card_agree}, \path{translate_mem}, \path{card_finset_card_le}, \path{monomialFunction_eq_one_iff}, \path{prod_mem}, \path{const_mem}, \path{affine_comp_mem}, \path{coordinate_mem}, \path{linear_mem}, \path{eq_zero_of_mem_reedMuller_of_vanishes}, \path{two_pow_le_mul_card}, in \path{B0162/HashingCertificate.lean}, \path{B0162/LinearCover.lean}, \path{B0162/AlgebraicNormalForm.lean}
\item[\cref{lem:explicit-dim}] \path{reedMullerDim_le_exp}, \path{logb_two_le_sub_one}, \path{one_le_logb_two}, \path{reedMullerDim_ceil_bound}, in \path{B0162/ReedMullerBound.lean}
\item[\cref{cor:quotients}] \path{cor_least_cover}, \path{cor_quotient}, \path{exists_linearMap_ker_eq}, \path{map_eq_map_iff}, \path{cor_quotient_all}, \path{thm_cover}, \path{R0399}, in \path{P0051/Covers.lean}, \path{P0051/Corollaries.lean}, \path{P0051/Theorems.lean}, \path{B0162/Verify.lean}
\item[\cref{cor:affine}] \path{cor_affine}, \path{cor_affine_eq}, \path{exists_affine_of_hasDegreeAtMost_one}, \path{card_ker_mul_pow_rank}, \path{card_filter_mulVec_eq_le}, \path{exists_rank_eq_minRank}, \path{minRank_le}, \path{rank_add_finrank_ker}, in \path{P0051/Degree.lean}, \path{B0162/Basic.lean}, \path{B0162/LinearSolutions.lean}
\item[\cref{def:intersection}] \path{KSubset}, \path{intersectionMatrix}, in \path{B0162/Statements/Main.lean}
\item[\cref{thm:degree}] \path{DegreeBound}, \path{R0398}, \path{R0396}, \path{degree_bound}, \path{optimal_exponent}, \path{cor_affine}, \path{le_sub_logb_card}, \path{cor_sharp_exponent}, \path{thm_degree}, \path{thm_density}, \path{cor_degree_exponent}, in \path{B0162/Statements/Main.lean}, \path{B0162/Verify.lean}, \path{B0162/DegreeBound.lean}, \path{B0162/OptimalExponent.lean}, \path{P0051/Degree.lean}, \path{P0051/Theorems.lean}, \path{P0051/Corollaries.lean}
\item[\cref{cor:decoder}] \path{cor_decoder_solutions}, \path{cor_decoder_solutions_root}, \path{cor_decoder_solutions_eventually}, \path{sum_countVector}, \path{ascFactorial_mul_choose_eq}, \path{sub_pow_le_mul_minRank}, \path{cor_intersection_minRank}, \path{pow_mul_choose_le}, \path{pow_mul_descFactorial_le}, \path{ascFactorial_le_descFactorial}, \path{factorial_ratio_le}, \path{exists_large_solutions}, \path{decoder_countVector}, \path{card_pair_zmod}, in \path{P0051/Decoder.lean}, \path{P0051/Corollaries.lean}, \path{B0162/OptimalExponent.lean}
\item[\cref{lem:moment}] \path{tupleCombination}, \path{hitCount}, \path{deviation}, \path{logMoment}, \path{sum_hitCount}, \path{logMoment_nonneg}, \path{sum_logMoment_cons_le}, \path{sum_logMoment_le}, \path{logMoment_zero_le}, \path{card_logMoment_gt_le}, \path{card_lt_deviation_le}, \path{card_logMoment_gt_le_mul}, in \path{B0162/HashingMoment.lean}, \path{B0162/UniformHashing.lean}
\item[\cref{lem:compress}] \path{exists_combination_card_le}, \path{combination_mem}, \path{card_combination_vanish}, \path{exists_relaxation}, \path{card_level_mul}, \path{card_dotProduct_eq_zero}, \path{hasDegreeAtMost_iff}, in \path{B0162/HashingCertificate.lean}, \path{B0162/UniformHashing.lean}, \path{B0162/RowFull.lean}, \path{B0162/AlgebraicNormalForm.lean}
\item[\cref{thm:hashing}] \path{UniformHashing}, \path{R0400}, \path{uniform_hashing}, \path{le_hitCount_of_logMoment_le}, \path{hitCount_le_of_logMoment_le}, \path{neg_le_of_two_pow_le}, \path{hitCount_mono}, \path{hitCount_eq_card_filter}, \path{tupleLinearMap_apply}, \path{two_pow_le_four_mul_card_linearIndependent}, \path{card_linearIndependent_filter}, \path{card_linearIndependent_span_eq}, \path{finrank_span_of_linearIndependent}, \path{two_pow_le_four_mul_prod}, \path{prod_one_sub_two_pow_ge}, \path{prod_one_sub_ge}, \path{sum_range_two_pow}, \path{card_linearIndependent}, \path{hashing_condition}, \path{logb_two_one_add_le}, \path{logb_two_exp_le}, \path{logb_two_natCast_le}, \path{logb_two_eight_div}, \path{reedMullerDim_le_exp}, \path{logb_two_le_sub_one}, \path{one_le_logb_two}, \path{two_rpow_sub_logb}, \path{sub_logb_nonneg}, \path{thm_hashing}, in \path{B0162/Statements/Main.lean}, \path{B0162/Verify.lean}, \path{B0162/UniformHashing.lean}, \path{B0162/HashingCertificate.lean}, \path{B0162/HashingSubspaces.lean}, \path{Mathlib/LinearAlgebra/Matrix/GeneralLinearGroup/Card.lean}, \path{B0162/HashingConstant.lean}, \path{B0162/ReedMullerBound.lean}, \path{B0162/LinearCoverBound.lean}, \path{P0051/Theorems.lean}
\item[\cref{cor:surjections}] \path{cor_surjections}, \path{natCard_surj_filter}, \path{natCard_surj_ker_eq}, \path{map_eq_map_iff}, \path{R0400}, in \path{P0051/Covers.lean}, \path{B0162/Verify.lean}
\end{itemize}
\end{small}

\end{document}